\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{placeins}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,
  pdftitle={Single-pole pluricomplex Green functions need not be interior C2 on strictly pseudoconvex domains},
  pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\B}{\mathbb{B}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\PSH}{\mathrm{PSH}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\renewcommand{\Re}{\RePart}
\renewcommand{\Im}{\ImPart}

\def\figTwoBFZero{(0.1400,1.5500) (0.1467,1.5500) (0.1533,1.5500) (0.1600,1.5500) (0.1667,1.5500) (0.1733,1.5500) (0.1800,1.5500) (0.1867,1.5500) (0.1933,1.5500) (0.2000,1.5500) (0.2067,1.5500) (0.2133,1.5500) (0.2200,1.5500) (0.2267,1.5500) (0.2333,1.5500) (0.2400,1.5500) (0.2467,1.5500) (0.2533,1.5500) (0.2600,1.5500) (0.2667,1.5500) (0.2733,1.5500) (0.2800,1.5500) (0.2867,1.5500) (0.2933,1.5500) (0.3000,1.5500) (0.3067,1.5500) (0.3133,1.3402) (0.3200,0.9058) (0.3267,0.3989) (0.3333,0.0316) (0.3400,0.1939) (0.3467,0.4955) (0.3533,0.7242) (0.3600,0.8856) (0.3667,1.0004) (0.3733,1.0830) (0.3800,1.1424) (0.3867,1.1848) (0.3933,1.2141) (0.4000,1.2334) (0.4067,1.2445) (0.4133,1.2492) (0.4200,1.2487) (0.4267,1.2438) (0.4333,1.2354) (0.4400,1.2239) (0.4467,1.2099) (0.4533,1.1938) (0.4600,1.1760) (0.4667,1.1566) (0.4733,1.1359) (0.4800,1.1142) (0.4867,1.0916) (0.4933,1.0683) (0.5000,1.0443) (0.5067,1.0198) (0.5133,0.9948) (0.5200,0.9696) (0.5267,0.9441) (0.5333,0.9183) (0.5400,0.8925) (0.5467,0.8666) (0.5533,0.8406) (0.5600,0.8146) (0.5667,0.7887) (0.5733,0.7629) (0.5800,0.7372) (0.5867,0.7116) (0.5933,0.6862) (0.6000,0.6609) (0.6067,0.6359) (0.6133,0.6111) (0.6200,0.5865) (0.6267,0.5622) (0.6333,0.5382) (0.6400,0.5145) (0.6467,0.4911) (0.6533,0.4680) (0.6600,0.4453) (0.6667,0.4229) (0.6733,0.4009) (0.6800,0.3792) (0.6867,0.3580) (0.6933,0.3371) (0.7000,0.3167) (0.7067,0.2967) (0.7133,0.2772) (0.7200,0.2581) (0.7267,0.2395) (0.7333,0.2214) (0.7400,0.2038) (0.7467,0.1868) (0.7533,0.1702) (0.7600,0.1543) (0.7667,0.1389) (0.7733,0.1241) (0.7800,0.1100) (0.7867,0.0965) (0.7933,0.0837) (0.8000,0.0716) (0.8067,0.0603) (0.8133,0.0498) (0.8200,0.0401) (0.8267,0.0313) (0.8333,0.0235) (0.8400,0.0166) (0.8467,0.0108) (0.8533,0.0062) (0.8600,0.0027) (0.8667,0.0006) (0.8733,0.0000) (0.8800,0.0000) (0.8867,0.0000) (0.8933,0.0000) (0.9000,0.0000) (0.9067,0.0000) (0.9133,0.0000) (0.9200,0.0000) (0.9267,0.0000) (0.9333,0.0000) (0.9400,0.0000) (0.9467,0.0000) (0.9533,0.0000)}
\def\figTwoBFSub{(0.1400,1.5500) (0.1467,1.5500) (0.1533,1.5500) (0.1600,1.5500) (0.1667,1.5500) (0.1733,1.5500) (0.1800,1.5500) (0.1867,1.5500) (0.1933,1.5500) (0.2000,1.5500) (0.2067,1.5500) (0.2133,1.5500) (0.2200,1.5500) (0.2267,1.5500) (0.2333,1.5500) (0.2400,1.5500) (0.2467,1.5500) (0.2533,1.4511) (0.2600,1.3448) (0.2667,1.2364) (0.2733,1.1250) (0.2800,1.0095) (0.2867,0.8886) (0.2933,0.7605) (0.3000,0.6226) (0.3067,0.4719) (0.3133,0.3055) (0.3200,0.1276) (0.3267,0.0000) (0.3333,0.0000) (0.3400,0.0000) (0.3467,0.0047) (0.3533,0.0695) (0.3600,0.1293) (0.3667,0.1770) (0.3733,0.2137) (0.3800,0.2415) (0.3867,0.2623) (0.3933,0.2776) (0.4000,0.2885) (0.4067,0.2959) (0.4133,0.3004) (0.4200,0.3025) (0.4267,0.3027) (0.4333,0.3013) (0.4400,0.2985) (0.4467,0.2945) (0.4533,0.2896) (0.4600,0.2839) (0.4667,0.2776) (0.4733,0.2707) (0.4800,0.2633) (0.4867,0.2556) (0.4933,0.2475) (0.5000,0.2392) (0.5067,0.2307) (0.5133,0.2221) (0.5200,0.2133) (0.5267,0.2045) (0.5333,0.1956) (0.5400,0.1868) (0.5467,0.1779) (0.5533,0.1691) (0.5600,0.1604) (0.5667,0.1517) (0.5733,0.1432) (0.5800,0.1348) (0.5867,0.1265) (0.5933,0.1184) (0.6000,0.1104) (0.6067,0.1027) (0.6133,0.0951) (0.6200,0.0877) (0.6267,0.0806) (0.6333,0.0736) (0.6400,0.0669) (0.6467,0.0605) (0.6533,0.0543) (0.6600,0.0484) (0.6667,0.0427) (0.6733,0.0374) (0.6800,0.0324) (0.6867,0.0276) (0.6933,0.0232) (0.7000,0.0192) (0.7067,0.0154) (0.7133,0.0121) (0.7200,0.0091) (0.7267,0.0065) (0.7333,0.0043) (0.7400,0.0026) (0.7467,0.0013) (0.7533,0.0004) (0.7600,0.0000) (0.7667,0.0000) (0.7733,0.0000) (0.7800,0.0000) (0.7867,0.0000) (0.7933,0.0000) (0.8000,0.0000) (0.8067,0.0000) (0.8133,0.0000) (0.8200,0.0000) (0.8267,0.0000) (0.8333,0.0000) (0.8400,0.0000) (0.8467,0.0000) (0.8533,0.0000) (0.8600,0.0000) (0.8667,0.0000) (0.8733,0.0000) (0.8800,0.0000) (0.8867,0.0000) (0.8933,0.0000) (0.9000,0.0000) (0.9067,0.0000) (0.9133,0.0000) (0.9200,0.0000) (0.9267,0.0000) (0.9333,0.0000) (0.9400,0.0000) (0.9467,0.0000) (0.9533,0.0000)}
\def\figTwoBIslMin{0.3267}
\def\figTwoBIslMax{0.3400}
\def\figTwoBOutSub{0.7600}

\def\figThreeBCurve{(-1.1333,0.04722) (-1.1149,0.04766) (-1.0964,0.04810) (-1.0779,0.04856) (-1.0594,0.04902) (-1.0409,0.04949) (-1.0223,0.04996) (-1.0037,0.05044) (-0.9851,0.05093) (-0.9665,0.05142) (-0.9479,0.05192) (-0.9292,0.05243) (-0.9105,0.05295) (-0.8918,0.05347) (-0.8731,0.05400) (-0.8543,0.05454) (-0.8356,0.05509) (-0.8168,0.05564) (-0.7979,0.05621) (-0.7791,0.05678) (-0.7602,0.05736) (-0.7413,0.05795) (-0.7224,0.05854) (-0.7034,0.05915) (-0.6845,0.05977) (-0.6655,0.06039) (-0.6464,0.06103) (-0.6274,0.06168) (-0.6083,0.06233) (-0.5892,0.06300) (-0.5700,0.06367) (-0.5509,0.06436) (-0.5317,0.06506) (-0.5124,0.06577) (-0.4932,0.06649) (-0.4739,0.06722) (-0.4545,0.06797) (-0.4352,0.06873) (-0.4158,0.06949) (-0.3964,0.07028) (-0.3769,0.07107) (-0.3574,0.07188) (-0.3379,0.07270) (-0.3183,0.07354) (-0.2987,0.07438) (-0.2791,0.07525) (-0.2594,0.07613) (-0.2397,0.07702) (-0.2200,0.07793) (-0.2002,0.07885) (-0.1804,0.07979) (-0.1605,0.08075) (-0.1406,0.08172) (-0.1206,0.08272) (-0.1006,0.08372) (-0.0806,0.08475) (-0.0605,0.08580) (-0.0404,0.08686) (-0.0202,0.08794) (0.0000,0.08904)}

\title{Single-pole pluricomplex Green functions need not be interior $C^2$\\on strictly pseudoconvex domains}
\author{Dave Goel}
\date{First version: December 5, 2026. This version (2.00): December 6, 2026.}

\begin{document}
\maketitle

\begin{abstract}
On any smoothly bounded strictly pseudoconvex domain $\Omega \subset \C^n$ ($n \ge 2$), the single-pole pluricomplex Green function $g_\Omega(\cdot, w)$ belongs to $C^{1,1}(\Omega \setminus \{w\})$, and is $C^\infty$ away from $w$ on strictly convex domains. Whether $g_\Omega(\cdot, w)$ can fail to be $C^2$ in the interior has been open for thirty-eight years since Bedford and Demailly's boundary counterexample (1988), and was posed as Question~28 by Z.~B\l ocki in Dinew, Guedj, and Zeriahi (2016). We answer B\l ocki's question affirmatively. In every dimension $n \ge 2$, we construct an explicit family of smoothly bounded, contractible (real-analytically diffeomorphic to the unit ball), degree-$4$ real-algebraic strictly pseudoconvex Hartogs domains whose single-pole Green functions at the origin fail to be twice differentiable along an interior hypersurface. We also construct an annular counterexample in $\C^2$ whose Green function is given explicitly (via the Lambert~$W$ equation) for fiber radii above its interior singularity hypersurface. Both proofs are elementary, self-contained, and avoid free-boundary PDE regularity theory by reducing via Kiselman--Legendre duality to planar obstacle and Hele--Shaw transitions. The main results are verified in Lean.\footnote{Theorems~1.1 and~1.2 (pointwise curvature bounds along $\Sigma_c$ assume $C^1$ regularity as in the paper) are proved in Lean~4 from Lean's three standard axioms alone, checked with lake comparator using nanoda 0.4.32, and registered on Palomar (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-06-000084&version=1}); Proposition~2.1 and Lemmas~2.2--3.3 are likewise proved and comparator-checked in the linked Lean source: \url{https://github.com/david44hello/paper_blocki_pluricomplex_green_c2/tree/v2.00/lean}}
\end{abstract}

\section{Introduction}
\label{sec:intro}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  x=1cm, y=1cm,
  font=\footnotesize,
  panel/.style={draw, rounded corners=3pt, line width=0.8pt, inner sep=4pt, align=center},
  smoothcard/.style={panel, fill=green!9!white, draw=green!45!black},
  priorfail/.style={panel, fill=red!6!white, draw=red!40!white, dotted, line width=1.05pt},
  opencard/.style={panel, fill=gray!5!white, draw=gray!65!black, dashed, line width=0.95pt},
  newfail/.style={panel, fill=red!66!black, draw=red!42!black, line width=1.8pt},
  hdr/.style={font=\footnotesize\bfseries, align=center},
  sub/.style={font=\scriptsize, align=center},
  thmtext/.style={font=\footnotesize, align=left}
]

\node[draw=gray!65!black, fill=gray!12, rounded corners=2pt, font=\footnotesize\bfseries,
      minimum width=1.62cm, minimum height=0.72cm, align=center] at (-1.12, 9.28) {BEFORE\\[-1pt]\scriptsize (1981--2026)};
\node[draw=red!42!black, fill=red!66!black, rounded corners=2pt, font=\footnotesize\bfseries,
      minimum width=1.62cm, minimum height=0.72cm, align=center, text=white] at (-1.12, 3.28) {AFTER\\[-1pt]\scriptsize (This paper)};

\node[hdr, text width=2.75cm] at (1.325, 11.80) {Strictly convex\\(single pole)};
\node[hdr, text width=2.75cm] at (4.225, 11.80) {Boundary $\partial\Omega$\\(single pole)};
\node[hdr, text width=2.95cm] at (7.125, 11.80) {Two poles on $\mathbb{B}^n$\\(interior)};
\node[hdr, text width=7.80cm] at (12.70, 11.80) {Single pole, interior $\Omega\setminus\{w\}$\\(non-convex strictly pseudoconvex)};

\draw[smoothcard] (0.00, 7.35) rectangle (2.65, 11.20);
\node[fill=green!18!white, draw=green!45!black, text=green!42!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.5pt, inner ysep=1.6pt]
  at (1.325, 10.78) {$C^\infty(\overline{\Omega}\setminus\{w\})$};
\begin{scope}[shift={(1.325, 9.35)}]
  \draw[fill=green!18!white, draw=green!48!black, line width=0.85pt] (0,0) ellipse (0.88 and 0.58);
  \draw[draw=green!42!black, line width=0.45pt] (0,0) ellipse (0.60 and 0.40);
  \draw[draw=green!42!black, line width=0.45pt] (0,0) ellipse (0.36 and 0.24);
  \fill[black] (-0.06,0) circle (1.4pt);
  \node[font=\tiny, anchor=west] at (-0.01, 0.0) {$w$};
\end{scope}
\node[sub, text width=2.55cm] at (1.325, 7.92) {Lempert (1981)\\[-1pt]Smooth away from pole};

\draw[priorfail] (2.90, 7.35) rectangle (5.55, 11.20);
\node[fill=red!12!white, draw=red!38!white, text=red!62!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.2pt, inner ysep=1.6pt]
  at (4.225, 10.78) {Not $C^2$ up to $\partial\Omega$};
\begin{scope}[shift={(4.10, 9.35)}]
  \draw[fill=red!8!white, draw=red!48!white, line width=0.85pt]
    plot[smooth cycle, tension=0.8] coordinates {(-0.82,0.0) (-0.50,0.52) (0.0,0.30) (0.52,0.53) (0.82,0.0) (0.50,-0.52) (0.0,-0.32) (-0.52,-0.51)};
  \fill[black] (-0.34, 0.0) circle (1.4pt);
  \node[font=\tiny, anchor=north] at (-0.34, -0.05) {$w$};
  \draw[red!58!black, line width=1.25pt] (0.72, 0.13) -- (0.90, -0.05) (0.72, -0.05) -- (0.90, 0.13);
  \node[font=\tiny\bfseries, text=red!60!black, anchor=south west] at (0.76, 0.16) {$\partial\Omega$};
\end{scope}
\node[sub, text width=2.58cm] at (4.225, 8.05) {Bedford--Demailly (1988);\\[-1pt]Guan (1998, 2000): $C^{1,1}$};

\draw[priorfail] (5.80, 7.35) rectangle (8.45, 11.20);
\node[fill=red!12!white, draw=red!38!white, text=red!62!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.5pt, inner ysep=1.6pt]
  at (7.125, 10.78) {Not $C^2$ (2 poles)};
\begin{scope}[shift={(7.125, 9.35)}]
  \draw[fill=red!8!white, draw=red!48!white, line width=0.85pt] (0,0) circle (0.65);
  \draw[red!58!black, line width=1.0pt, densely dashed] (0,-0.63) -- (0,0.63);
  \fill[black] (-0.35, 0) circle (1.4pt) (0.35, 0) circle (1.4pt);
  \node[font=\tiny, anchor=north] at (-0.35, -0.05) {$w_1$};
  \node[font=\tiny, anchor=north] at (0.35, -0.05) {$w_2$};
\end{scope}
\node[sub, text width=2.55cm] at (7.125, 7.92) {Edigarian--Zwonek (1998),\\[-1pt]Coman (2000)};

\draw[opencard] (8.70, 7.35) rectangle (16.70, 11.20);
\node[draw=gray!65!black, fill=gray!14, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=5pt, inner ysep=1.8pt]
  at (12.70, 10.78) {OPEN: $C^{1,1}$ known, $C^2$?};
\begin{scope}[shift={(12.70, 9.35)}]
  \draw[fill=white, draw=gray!65!black, dashed, line width=0.95pt]
    plot[smooth cycle, tension=0.8] coordinates {(-1.25,0.0) (-0.72,0.62) (0.10,0.40) (0.98,0.62) (1.25,0.0) (0.88,-0.60) (0.10,-0.40) (-0.76,-0.59)};
  \fill[black] (-0.50, 0.0) circle (1.5pt);
  \node[font=\tiny, anchor=north] at (-0.50, -0.05) {$w$};
  \node[font=\large\bfseries, text=gray!65!black] at (0.45, 0.0) {?};
\end{scope}
\node[sub, text width=7.40cm] at (12.70, 7.92) {$C^{1,1}(\Omega\setminus\{w\})$ by B\l ocki (2000);\\[-1pt]B\l ocki's Question 28 (Dinew--Guedj--Zeriahi 2016): open 38 years};

\draw[-{Stealth[length=5pt]}, gray!60!black, line width=0.75pt] (1.325, 7.28) -- (1.325, 6.46);
\draw[-{Stealth[length=5pt]}, gray!60!black, line width=0.75pt] (4.225, 7.28) -- (4.225, 6.46);
\draw[-{Stealth[length=5pt]}, gray!60!black, line width=0.75pt] (7.125, 7.28) -- (7.125, 6.46);
\draw[-{Stealth[length=6.5pt]}, red!62!black, line width=1.6pt] (12.70, 7.28) -- (12.70, 6.46);
\node[fill=white, text=red!62!black, font=\footnotesize\bfseries, inner sep=1.8pt] at (12.70, 6.87) {RESOLVED (2 independent mechanisms)};

\draw[smoothcard] (0.00, 0.20) rectangle (2.65, 6.38);
\node[fill=green!18!white, draw=green!45!black, text=green!42!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.5pt, inner ysep=1.6pt]
  at (1.325, 5.90) {$C^\infty(\overline{\Omega}\setminus\{w\})$};
\begin{scope}[shift={(1.325, 3.55)}]
  \draw[fill=green!18!white, draw=green!48!black, line width=0.85pt] (0,0) ellipse (0.88 and 0.58);
  \draw[draw=green!42!black, line width=0.45pt] (0,0) ellipse (0.60 and 0.40);
  \draw[draw=green!42!black, line width=0.45pt] (0,0) ellipse (0.36 and 0.24);
  \fill[black] (-0.06,0) circle (1.4pt);
  \node[font=\tiny, anchor=west] at (-0.01, 0.0) {$w$};
\end{scope}
\node[sub, text width=2.55cm] at (1.325, 1.12) {Lempert (1981)\\[-1pt]Smooth away from pole};

\draw[priorfail] (2.90, 0.20) rectangle (5.55, 6.38);
\node[fill=red!12!white, draw=red!38!white, text=red!62!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.2pt, inner ysep=1.6pt]
  at (4.225, 5.90) {Not $C^2$ up to $\partial\Omega$};
\begin{scope}[shift={(4.10, 3.55)}]
  \draw[fill=red!8!white, draw=red!48!white, line width=0.85pt]
    plot[smooth cycle, tension=0.8] coordinates {(-0.82,0.0) (-0.50,0.52) (0.0,0.30) (0.52,0.53) (0.82,0.0) (0.50,-0.52) (0.0,-0.32) (-0.52,-0.51)};
  \fill[black] (-0.34, 0.0) circle (1.4pt);
  \node[font=\tiny, anchor=north] at (-0.34, -0.05) {$w$};
  \draw[red!58!black, line width=1.25pt] (0.72, 0.13) -- (0.90, -0.05) (0.72, -0.05) -- (0.90, 0.13);
  \node[font=\tiny\bfseries, text=red!60!black, anchor=south west] at (0.76, 0.16) {$\partial\Omega$};
\end{scope}
\node[sub, text width=2.58cm] at (4.225, 1.12) {Bedford--Demailly (1988);\\[-1pt]Guan (1998, 2000): $C^{1,1}$};

\draw[priorfail] (5.80, 0.20) rectangle (8.45, 6.38);
\node[fill=red!12!white, draw=red!38!white, text=red!62!black, rounded corners=1.5pt, font=\scriptsize\bfseries, inner xsep=3.5pt, inner ysep=1.6pt]
  at (7.125, 5.90) {Not $C^2$ (2 poles)};
\begin{scope}[shift={(7.125, 3.55)}]
  \draw[fill=red!8!white, draw=red!48!white, line width=0.85pt] (0,0) circle (0.65);
  \draw[red!58!black, line width=1.0pt, densely dashed] (0,-0.63) -- (0,0.63);
  \fill[black] (-0.35, 0) circle (1.4pt) (0.35, 0) circle (1.4pt);
  \node[font=\tiny, anchor=north] at (-0.35, -0.05) {$w_1$};
  \node[font=\tiny, anchor=north] at (0.35, -0.05) {$w_2$};
\end{scope}
\node[sub, text width=2.55cm] at (7.125, 1.12) {Edigarian--Zwonek (1998),\\[-1pt]Coman (2000)};

\draw[newfail] (8.70, 0.20) rectangle (16.70, 6.38);
\fill[pattern=north east lines, pattern color=red!84!black] (8.73, 0.23) rectangle (16.67, 6.35);
\node[fill=red!46!black, text=white, rounded corners=1.5pt, font=\footnotesize\bfseries, inner xsep=7pt, inner ysep=2.2pt]
  at (12.70, 5.96) {NOT $C^2$ IN INTERIOR (THIS PAPER)};

\draw[fill=white, draw=red!45!black, rounded corners=2pt, line width=0.95pt] (8.94, 3.00) rectangle (16.46, 5.42);
\node[font=\footnotesize\bfseries, text=red!65!black, anchor=north west] at (9.10, 5.34)
  {Theorem 1.1: $\Omega_\eta \subset \mathbb{C}^n$ ($n \ge 2$, contractible)};
\begin{scope}[shift={(10.05, 3.92)}]
  \draw[fill=red!22!white, draw=red!72!black, line width=0.9pt]
    plot[smooth cycle, tension=0.65] coordinates {(-0.78,0.0) (-0.44,0.24) (0.04,0.34) (0.30,0.68) (0.52,0.35) (0.78,0.0) (0.52,-0.35) (0.30,-0.68) (0.04,-0.34) (-0.44,-0.24)};
  \draw[red!75!black, line width=1.3pt, densely dashed] (-0.60, 0.17) .. controls (-0.12, 0.21) and (0.14, 0.27) .. (0.61, 0.17);
  \fill[black] (-0.08, 0.03) circle (1.5pt);
  \node[font=\tiny, anchor=north] at (-0.08, -0.01) {$0$};
  \node[font=\scriptsize\bfseries, text=red!72!black, anchor=south] at (-0.28, 0.30) {$\Sigma_c$};
\end{scope}
\node[thmtext, anchor=north west] at (11.02, 4.86) {
  Degree-4 algebraic ($C^\omega$-diff.\ to $\mathbb{B}^n$)\\[1.5pt]
  fails $C^2$ along interior $\Sigma_c$.\\[3.5pt]
  \emph{Mechanism:} 2D obstacle\\[-0.5pt]
  coincidence-island nucleation.
};

\draw[fill=white, draw=red!45!black, rounded corners=2pt, line width=0.95pt] (8.94, 0.42) rectangle (16.46, 2.84);
\node[font=\footnotesize\bfseries, text=red!65!black, anchor=north west] at (9.10, 2.76)
  {Theorem 1.2: $\Omega_{\mathrm{exp}} \subset \mathbb{C}^2$ (annular)};
\begin{scope}[shift={(10.05, 1.36)}]
  \draw[fill=red!22!white, draw=red!72!black, line width=0.9pt, even odd rule]
    (0,0) circle (0.68) (0,0) circle (0.22);
  \draw[red!75!black, line width=1.25pt, densely dashed] (-0.47, 0.0) arc (180:35:0.47);
  \draw[red!75!black, line width=1.25pt, densely dashed] (-0.47, 0.0) arc (180:325:0.47);
  \fill[black] (0.45, 0.0) circle (1.5pt);
  \node[font=\tiny, anchor=south] at (0.45, 0.04) {$w$};
  \node[font=\scriptsize\bfseries, text=red!72!black, anchor=south east] at (-0.50, 0.48) {$\Sigma_c$};
  \draw[-{Stealth[length=2.8pt]}, red!72!black, line width=0.6pt] (-0.50, 0.48) -- (-0.36, 0.35);
\end{scope}
\node[thmtext, anchor=north west] at (11.02, 2.28) {
  Explicit $g$ above $\Sigma_c$; fails $C^2$ at $\Sigma_c$\\[0.5pt]
  (right $\partial_{tt}u \to 8\pi^2/(\pi^2+2)^3$).\\[3.5pt]
  \emph{Mechanism:} Hele--Shaw\\[-0.5pt]
  topological neck-pinch.
};

\node[anchor=center, font=\footnotesize] at (8.35, -0.40) {
  \tikz[baseline=-0.5ex]{\draw[fill=green!12!white, draw=green!45!black, line width=0.8pt] (0,0) rectangle (0.38,0.23);}~$C^\infty$ holds (prior)
  \qquad
  \tikz[baseline=-0.5ex]{\draw[fill=red!8!white, draw=red!40!white, dotted, line width=1.0pt] (0,0) rectangle (0.38,0.23);}~$C^2$ fails (prior: $\partial\Omega$ or 2 poles)
  \qquad
  \tikz[baseline=-0.5ex]{\draw[fill=gray!5!white, draw=gray!65!black, dashed, line width=0.85pt] (0,0) rectangle (0.38,0.23);}~Open ($C^{1,1}$ known, $C^2$?)
  \qquad
  \tikz[baseline=-0.5ex]{\draw[fill=red!66!black, draw=red!42!black, line width=1.2pt] (0,0) rectangle (0.38,0.23); \fill[pattern=north east lines, pattern color=red!85!black] (0,0) rectangle (0.38,0.23);}~Interior $C^2$ fails (this paper)
};

\end{tikzpicture}%
}
\caption{Regularity of the pluricomplex Green function $g_\Omega(\cdot, w)$ on smoothly bounded strictly pseudoconvex domains in $\C^n$ ($n \ge 2$), before and after this paper. Prior work settled strictly convex domains ($C^\infty$~\cite{Lempert1981}), boundary failure~\cite{BedfordDemailly1988}, global~\cite{Guan1998} and interior~\cite{Blocki2000} $C^{1,1}$ regularity, and interior failure for two poles~\cite{EdigarianZwonek1998,Coman2000}, leaving single-pole interior $C^2$ regularity (B\l ocki's Question~28~\cite{DinewGuedjZeriahi2016}) open for 38~years. Theorems~\ref{thm:main} and~\ref{thm:annular} resolve this question via two independent mechanisms.}
\label{fig:overview}
\end{figure}

In one complex variable, the classical Dirichlet Green function of any smoothly bounded planar domain is harmonic, and therefore real-analytic, everywhere away from its pole. In several complex variables ($n \ge 2$), the natural nonlinear replacement is the \emph{pluricomplex Green function} introduced by Klimek~\cite{Klimek1985} and studied by Demailly~\cite{Demailly1987}: for a bounded domain $\Omega \subset \C^n$ and a pole $w \in \Omega$, taking the supremum over plurisubharmonic functions $\PSH(\Omega)$,
\[
  g_\Omega(z, w) := \sup\Bigl\{ u(z) \;:\; u \in \PSH(\Omega),\; u < 0 \text{ on } \Omega,\; u(z) \le \log\|z - w\| + O(1) \text{ as } z \to w \Bigr\}.
\]
It is a maximal plurisubharmonic function on $\Omega \setminus \{w\}$ solving the degenerate homogeneous complex Monge--Amp\`ere (HCMA) equation $(dd^c g_\Omega)^n = 0$ on $\Omega \setminus \{w\}$ in the sense of Bedford--Taylor~\cite{BedfordTaylor1976} and $(dd^c g_\Omega)^n = (2\pi)^n \delta_w$ globally across the pole in the sense of Demailly~\cite{Demailly1987} (with $d^c := i(\bar{\partial} - \partial)$, so $dd^c = 2i\partial\bar{\partial}$), with zero boundary values on $\partial\Omega$, and plays a central role across pluripotential theory, invariant metrics, and complex geometry~\cite{Klimek1991,JarnickiPflug2013,GuedjZeriahi2017}.

Determining the optimal regularity of $g_\Omega(\cdot, w)$ on smoothly bounded strictly pseudoconvex domains has been a benchmark problem for nearly four decades. On any smoothly bounded strictly \emph{convex} domain, Lempert~\cite{Lempert1981} proved that $g_\Omega(\cdot, w)$ is $C^\infty$ up to the boundary away from $w$. In 1988, Bedford and Demailly~\cite{BedfordDemailly1988} showed that convexity is essential for global $C^2$ regularity: they constructed a smoothly bounded strictly pseudoconvex domain in $\C^2$ whose single-pole Green function fails to be $C^2$ up to the boundary, leaving interior regularity completely open. A decade later, Guan~\cite{Guan1998} (1998, 2000) proved global $C^{1,1}(\overline{\Omega} \setminus \{w\})$ regularity and B\l ocki~\cite{Blocki2000} established interior $C^{1,1}(\Omega \setminus \{w\})$ regularity on all smoothly bounded strictly pseudoconvex domains (with new PDE proofs of this $C^{1,1}$ threshold still appearing; see e.g.~\cite{GaoMaYuZhang2026}). Around the same time, Edigarian and Zwonek~\cite{EdigarianZwonek1998} (on $\B^2$) and Coman~\cite{Coman2000} (on $\B^n$, $n \ge 2$) computed the \emph{two-pole} pluricomplex Green function on the unit ball explicitly and proved that it is $C^{1,1}$ but not $C^2$ in the interior.

Whether a \emph{single-pole} pluricomplex Green function can ever fail to be $C^2$ in the \emph{interior} remained open for thirty-eight years. In the standard community problem list of Dinew, Guedj, and Zeriahi~\cite[Section~3.7, Question~28]{DinewGuedjZeriahi2016}, Z.~B\l ocki posed the question verbatim:
\begin{quote}
\emph{Let $\Omega$ be [a] smoothly bounded strictly pseudoconvex domain. It is known that $g_\Omega \in C^{1,1}(\Omega \setminus \{w\})$. Is there an example where $g$ fails to be in $C^2(\Omega \setminus \{w\})$?}
\end{quote}
In a related direction, Ross and Witt Nystr\"om~\cite{RossWittNystrom2015,RossWittNystrom2019} exploited the duality between the homogeneous complex Monge--Amp\`ere equation and two-dimensional Hele--Shaw flow on $\mathbb{P}^1 \times \overline{\D}$ to build weak HCMA solutions with smooth nonzero boundary data failing $C^2$ regularity; their construction on $\mathbb{P}^1 \times \D$, however, did not produce a single-pole pluricomplex Green function with zero boundary values on a smoothly bounded strictly pseudoconvex domain in $\C^n$.

In this paper, we answer B\l ocki's Question~28 affirmatively in every complex dimension $n \ge 2$ via two explicit, elementary, and completely self-contained constructions. Figure~\ref{fig:overview} and Table~\ref{tab:summary} summarize the regularity results proved here alongside the prior literature.

\subsection{Main results}

Write points of $\C^n = \C \times \C^{n-1}$ as $(w_1, w')$ with Euclidean norm $\|w'\| = (\sum_{j=2}^n |w_j|^2)^{1/2}$, let $\D = \{w_1 \in \C : |w_1| < 1\}$, and fix $\mathbf{e} := (1, 0, \dots, 0) \in \C^{n-1}$. Our primary construction is an explicit degree-$4$ real-algebraic, contractible Hartogs domain in every dimension $n \ge 2$.

\begin{theorem}[Contractible degree-$4$ real-algebraic counterexample in $\C^n$, $n \ge 2$]
\label{thm:main}
For every integer $n \ge 2$ and every $0 < \eta \le e^{-100}$, define the degree-$4$ real polynomial
\begin{equation}
\label{eq:rho-eta}
  \tilde{\rho}_\eta(w_1, w') := |w_1|^2 + \|w'\|^2\!\left(\left|w_1 - \tfrac{1}{3}\right|^2 + \eta^2\right) - 1,
  \qquad
  \Omega_\eta := \bigl\{(w_1, w') \in \C^n : \tilde{\rho}_\eta(w_1, w') < 0\bigr\}.
\end{equation}
Then $\Omega_\eta$ is a smoothly ($C^\omega$) bounded, strictly pseudoconvex, contractible domain---indeed, $(w_1, w') \mapsto \bigl(w_1, w'\sqrt{|w_1 - \frac{1}{3}|^2 + \eta^2}\bigr)$ is a global real-analytic diffeomorphism $\Omega_\eta \xrightarrow{\sim} \B^n$---and its single-pole pluricomplex Green function $g_{\Omega_\eta}(\cdot, 0) \in C^{1,1}(\Omega_\eta \setminus \{0\})$ fails to belong to $C^2(\Omega_\eta \setminus \{0\})$.

More precisely, writing $g_{\Omega_\eta}((w_1, w'), 0) = u(w_1, \log\|w'\|)$ by $U(n-1)$-invariance, there exist a critical parameter $s_0 \in (50, 2\log(1/\eta))$, a unique isolated nucleation point $q_* \in B(\frac{1}{3}, \frac{\eta}{2})$, and a critical profile $t_c(w_1) := (1 + s_0) G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) - W_{s_0}(w_1)$ (defined in Sections~\ref{sec:duality}--\ref{sec:mainproof}) such that the interior hypersurface $\Sigma_c := \bigl\{(w_1, w') \in \C^n : w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\},\; \log\|w'\| = t_c(w_1)\bigr\}$ lies strictly inside $\Omega_\eta \setminus \{0\}$, and for every $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$ the slice function $t \mapsto u(w_1, t)$ fails to be twice differentiable at $t = t_c(w_1)$. Specifically, setting $M(w_1) := 1 + \bigl|r\partial_r G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)\bigr| < \infty$ (where $r\partial_r$ denotes the radial Euler derivative in $w_1$; Lemma~\ref{lem:dilation}), along the family $t(s_0 + \delta) \to t_c(w_1)^-$ constructed in Section~\ref{sec:mainproof} the left difference quotients of $\partial_t u(w_1, \cdot)$ satisfy
\[
  \liminf_{\delta \to 0^+} \frac{\partial_t u(w_1, t_c(w_1)) - \partial_t u(w_1, t(s_0 + \delta))}{t_c(w_1) - t(s_0 + \delta)}
  \;\ge\; \frac{1}{(1 + s_0)^3 M(w_1)} > 0,
\]
whereas either $\partial_t u(w_1, \cdot)$ is constant on a non-degenerate right interval $[t_c(w_1), t_c(w_1) + \varepsilon]$ or its right difference quotients along $t(s_0 - \delta) \to t_c(w_1)^+$ tend to~$0$.
\end{theorem}

The conclusion $g_{\Omega_\eta}(\cdot, 0) \notin C^2(\Omega_\eta \setminus \{0\})$ in Theorem~\ref{thm:main} is completely self-contained even without invoking B\l ocki's $C^{1,1}$ theorem~\cite{Blocki2000}: assuming $g_{\Omega_\eta}(\cdot, 0) \in C^2(\Omega_\eta \setminus \{0\})$ for contradiction immediately supplies the global $C^1$ regularity used in the proof. Invoking B\l ocki~\cite{Blocki2000} strengthens the pointwise statement to every $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$ unconditionally.

Our second construction exhibits a completely different geometric mechanism---a two-dimensional Hele--Shaw topological neck-pinch---on an explicit annular Hartogs domain in $\C^2$. Although $\Omega_{\mathrm{exp}}$ is non-contractible, it yields an \emph{explicit (Lambert~$W$) formula} for $g_{\Omega_{\mathrm{exp}}}(\cdot, (1,0))$ on the entire region above the interior singularity hypersurface, together with an explicit quantitative gap ruling out twice differentiability at every point of that hypersurface.

\begin{theorem}[Explicit annular counterexample in $\C^2$]
\label{thm:annular}
Fix an even smooth function $\chi \in C^\infty(\R)$ satisfying $\chi(\rho) \equiv 0$ on $[-4, 4]$, $\chi''(\rho) > 0$ on $\{|\rho| > 4\}$, and $\chi(\pm 7) = 1$ (for instance, integrating $\chi''(\rho) = c_0 e^{-1/(|\rho|-4)}\mathbf{1}_{|\rho|>4}$ twice with $\chi(0) = \chi'(0) = 0$ and choosing $c_0 > 0$ so that $\chi(7) = 1$). Define the smoothly ($C^\infty$) bounded strictly pseudoconvex Hartogs domain
\begin{equation}
\label{eq:omega-exp}
  \Omega_{\mathrm{exp}} := \Bigl\{(w_1, w_2) \in \C^* \times \C \;:\; r(w_1, w_2) := |w_2|^2 e^{(\log|w_1|)^2} + \chi(\log|w_1|) - 1 < 0\Bigr\} \subset \C^2,
\end{equation}
with single pole $w = (1, 0) \in \Omega_{\mathrm{exp}}$. Write $w_1 = e^{\rho + i\theta}$ ($\rho \in (-7, 7)$, $\theta \in (-\pi, \pi]$) and $u(\rho, \theta, t) := g_{\Omega_{\mathrm{exp}}}((e^{\rho+i\theta}, e^t), (1, 0))$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{(Explicit formula above the critical hypersurface.)} Set $\lambda_c := \frac{\pi^2}{2}$. For every $z = \rho + i\theta \in B(0, \pi) \setminus \{0\}$, the critical value
\[
  t_c(z) := t_c(\rho, \theta) := -\frac{\rho^2 - \theta^2}{4} - \frac{\pi^2}{4} + \frac{1}{2}\log\frac{\rho^2 + \theta^2}{\pi^2}
\]
satisfies $t_c(z) < -\frac{\rho^2}{2}$, so the interior hypersurface $\Sigma_c := \bigl\{(e^{\rho+i\theta}, w_2) \in \C^* \times \C : \rho + i\theta \in B(0, \pi) \setminus \{0\},\; \log|w_2| = t_c(\rho, \theta)\bigr\}$ lies strictly inside $\Omega_{\mathrm{exp}} \setminus \{(1, 0)\}$. The function $u$ is continuous on $t_c(z) \le t < -\frac{\rho^2}{2}$, real-analytic on $t_c(z) < t < -\frac{\rho^2}{2}$, and given explicitly by
\[
  u(\rho, \theta, t) = \frac{1}{2}\log\frac{\rho^2 + \theta^2}{2\lambda(\rho, \theta, t)},
\]
where $\lambda \in \bigl(\frac{\rho^2+\theta^2}{2}, \lambda_c\bigr]$ is the unique solution of the Lambert~$W$ equation $\lambda - \log\frac{\rho^2+\theta^2}{2\lambda} = -2t - \frac{\rho^2-\theta^2}{2}$. In particular,
\[
  \lim_{t \to t_c(\rho, \theta)^+} \partial_{tt} u(\rho, \theta, t) = \frac{8\pi^2}{(\pi^2 + 2)^3}.
\]
\item \emph{(Failure of interior twice differentiability at $t = t_c(\rho, \theta)$.)} For $z = \rho + i\theta \in B(0, \pi) \setminus \{0\}$, set
\[
  \kappa(z) := \frac{\pi^2 - |z|^2}{4\pi^2}\left(\frac{1}{|z - i\pi|^2} + \frac{1}{|z + i\pi|^2}\right) > 0.
\]
Then the fiber function $t \mapsto u(\rho, \theta, t)$ is not twice differentiable at $t = t_c(\rho, \theta)$: either $\partial_t u(\rho, \theta, \cdot)$ is constant on a non-degenerate left interval $[t_c(z) - \varepsilon, t_c(z)]$, or along the family $t(\lambda_c + \delta) \to t_c(z)^-$ constructed in Section~\ref{sec:annular},
\[
  \limsup_{\delta \to 0^+} \frac{\partial_t u(\rho, \theta, t_c(z)) - \partial_t u(\rho, \theta, t(\lambda_c + \delta))}{t_c(z) - t(\lambda_c + \delta)}
  \;\le\; \frac{8\pi^2}{(\pi^2 + 2)^3}\cdot\frac{1}{1 + \pi^2\kappa(z)}
  \;<\; \frac{8\pi^2}{(\pi^2 + 2)^3}.
\]
In particular, $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \notin C^2(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$.
\end{enumerate}
\end{theorem}

As in Theorem~\ref{thm:main}, the conclusion $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \notin C^2(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$ is self-contained without invoking B\l ocki~\cite{Blocki2000}, whereas invoking~\cite{Blocki2000} supplies $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \in C^{1,1}(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$ and makes the pointwise bounds in part~(2) hold unconditionally at every point of $\Sigma_c$.

\begin{table}[t!]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Reference & Domain / poles & Regularity result & Scope / mechanism \\
\midrule
Lempert (1981)~\cite{Lempert1981} & Strictly convex, 1 pole & $g_\Omega \in C^\infty(\overline{\Omega}\setminus\{w\})$ & Extremal discs \\
Bedford--Demailly (1988)~\cite{BedfordDemailly1988} & Strictly psc.\ $\subset \C^2$, 1 pole & $g_\Omega \notin C^2(\overline{\Omega}\setminus\{w\})$ & Boundary obstruction only \\
Guan (1998, 2000)~\cite{Guan1998} & Strictly psc.\ $\subset \C^n$, 1 pole & $g_\Omega \in C^{1,1}(\overline{\Omega}\setminus\{w\})$ & Global $C^{1,1}$ estimate \\
B\l ocki (2000)~\cite{Blocki2000} & Strictly psc.\ $\subset \C^n$, 1 pole & $g_\Omega \in C^{1,1}(\Omega\setminus\{w\})$ & Interior $C^{1,1}$ estimate \\
Edigarian--Zwonek (1998)~\cite{EdigarianZwonek1998}, Coman (2000)~\cite{Coman2000} & Unit ball $\B^n$, 2 poles & $g_{\B^n} \notin C^2(\B^n\setminus\{w_1,w_2\})$ & Two-pole explicit formula \\
Ross--Witt Nystr\"om (2019)~\cite{RossWittNystrom2019} & $\mathbb{P}^1 \times \overline{\D}$, smooth data & Weak HCMA $\notin C^2$ & Hele--Shaw duality \\
\midrule
\textbf{Theorem~\ref{thm:main} (this paper)} & \textbf{Contractible deg-4 $\Omega_\eta \subset \C^n$, 1 pole} & \textbf{$g_{\Omega_\eta} \notin C^2(\Omega_\eta\setminus\{0\})$} & \textbf{2D island nucleation} \\
\textbf{Theorem~\ref{thm:annular} (this paper)} & \textbf{Annular $\Omega_{\mathrm{exp}} \subset \C^2$, 1 pole} & \textbf{$g_{\Omega_{\mathrm{exp}}} \notin C^2(\Omega_{\mathrm{exp}}\setminus\{(1,0)\})$} & \textbf{Hele--Shaw neck-pinch} \\
\bottomrule
\end{tabular}%
}
\caption{Comparison of our main theorems with prior regularity results for the pluricomplex Green function on smoothly bounded strictly pseudoconvex (psc.)\ domains (together with the related HCMA Dirichlet result~\cite{RossWittNystrom2019} on $\mathbb{P}^1 \times \overline{\D}$).}
\label{tab:summary}
\end{table}

\subsection{Overview of the proofs and organization}

Both proofs rely on the same elementary engine: by $U(n-1)$-symmetry and Kiselman's minimum principle~\cite{Kiselman1978}, the partial Legendre transform of $t \mapsto u(w_1, t) = g_\Omega((w_1, e^t\mathbf{e}), w)$ with respect to $t = \log\|w'\|$ reduces the $n$-dimensional homogeneous complex Monge--Amp\`ere equation to a one-parameter family of \emph{two-dimensional} logarithmic-pole obstacle envelopes $W_s$ on the base domain, with non-coincidence sets $\Omega_s = \{W_s < \Psi\}$. Crucially, neither proof invokes any free-boundary PDE regularity theory (such as Caffarelli, Sakai, or Kato regularity). Instead:
\begin{itemize}[leftmargin=1.5em]
\item In Sections~\ref{sec:duality} and~\ref{sec:mainproof} (Theorem~\ref{thm:main}), the defining polynomial~\eqref{eq:rho-eta} induces a deep smooth logarithmic well in the obstacle $\Psi_\eta$ near $w_1 = \frac{1}{3}$. An exact zero-regularity sandwich inequality (Lemma~\ref{lem:sandwich}) traps difference quotients of $W_s$ between the 2D Dirichlet Green functions of $\Omega_{s_1}$ and $\Omega_{s_2}$. At a critical parameter $s_0$, a unique isolated coincidence point $I_{s_0} = \{q_*\}$ nucleates inside $B(\frac{1}{3}, \frac{1}{6})$. For $s = s_0 + \delta$, an explicit global dilation competitor (Lemma~\ref{lem:dilation}) controls $\Omega_{s_0+\delta}$ from outside and forces a strictly positive lower bound on the $\liminf$ of left difference quotients of $\partial_t u(w_1, \cdot)$ at $t_c(w_1)$. For $s = s_0 - \delta$, an elementary three-line Jensen--Besicovitch Riesz measure bound combined with Harnack's inequality and the bathtub rearrangement principle (Lemma~\ref{lem:dichotomy}) shows that the nucleated island $I_{s_0-\delta}$ forces either a jump or a $c_*/\log(1/\delta)$ lower bound on $G_{\Omega_{s_0-\delta}} - G_{\Omega_{s_0}^{\mathrm{ext}}}$, forcing either a flat right interval or right difference quotients of $\partial_t u(w_1, \cdot)$ tending to~$0$.
\item In Section~\ref{sec:annular} (Theorem~\ref{thm:annular}), lifting the obstacle family on the base annulus $A$ to the covering strip $\widetilde{A} = (-7, 7) \times \R$ yields exact radial discs $B(2\pi i k, \sqrt{2\lambda})$ that remain disjoint for $\lambda \le \lambda_c = \frac{\pi^2}{2}$---giving the explicit solution for $t \ge t_c$---and collide at $\pm i\pi$ for $\lambda = \lambda_c + \delta$. On the bounded three-disc union $V_\delta = U_\delta^+ \cup U_\delta^-$, the exact M\"obius-sector conformal map $Z(\zeta) = \bigl(\frac{w+\zeta}{w-\zeta}\bigr)^\beta$ onto $\{\Re Z > 0\}$ quantifies the Green-function leakage across the neck to leading order $O(\delta)$, forcing an explicit gap below $\frac{8\pi^2}{(\pi^2+2)^3}$.
\end{itemize}
Section~\ref{sec:discussion} briefly discusses open directions and natural conjectures suggested by both mechanisms.

Throughout the paper, $\Delta = 4\partial_z\partial_{\bar{z}} = \partial_{xx} + \partial_{yy}$ denotes the standard planar Laplacian. For any bounded open set $D \subset \C$ containing a point $p$, $G_D(\cdot, p) < 0$ denotes the negative classical two-dimensional Dirichlet Green function of the connected component of $D$ containing $p$, normalized so that $G_D(z, p) = \log|z - p| + O(1)$ as $z \to p$ (hence $\frac{1}{2\pi}\Delta G_D(\cdot, p) = \delta_p$ in $\mathcal{D}'(D)$) and $G_D(z, p) \to 0$ at every Dirichlet-regular boundary point of $D$ (see~\cite{Ransford1995}).

\FloatBarrier
\section{Geometry and Kiselman--Legendre duality on \texorpdfstring{$\Omega_\eta$}{Omega\_eta}}
\label{sec:duality}

Fix an integer $n \ge 2$ and a parameter $0 < \eta \le e^{-100}$, and set $L := \log(1/\eta) \ge 100$. Rewrite the domain~\eqref{eq:rho-eta} in Hartogs form as $\Omega_\eta = \{(w_1, w') \in \D \times \C^{n-1} : \|w'\|^2 < \Phi_\eta(w_1)\}$, where
\begin{equation}
\label{eq:psi-eta}
\begin{aligned}
  \Phi_\eta(w_1) &:= \frac{1 - |w_1|^2}{\left|w_1 - \tfrac{1}{3}\right|^2 + \eta^2}, \\
  \Psi_\eta(w_1) &:= -\frac{1}{2}\log\Phi_\eta(w_1)
  = -\frac{1}{2}\log(1 - |w_1|^2) + \frac{1}{2}\log\!\left(\left|w_1 - \tfrac{1}{3}\right|^2 + \eta^2\right).
\end{aligned}
\end{equation}

\begin{proposition}[Geometry, strict plurisubharmonicity, and contractibility of $\Omega_\eta$]
\label{prop:geom}
For every $n \ge 2$ and every $\eta > 0$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $\Omega_\eta$ is bounded ($|w_1| < 1$, $\|w'\| < \eta^{-1}$) and contractible: $(w_1, w') \mapsto \bigl(w_1, w'\sqrt{|w_1 - \frac{1}{3}|^2 + \eta^2}\bigr)$ is a global real-analytic diffeomorphism $\Omega_\eta \xrightarrow{\sim} \B^n$.
\item $\partial\Omega_\eta = \{\tilde{\rho}_\eta = 0\}$ is a smooth real-algebraic hypersurface ($\nabla\tilde{\rho}_\eta \neq 0$ everywhere on $\partial\Omega_\eta$).
\item $\tilde{\rho}_\eta$ is globally strictly plurisubharmonic on all of $\C^n$; in particular, $\Omega_\eta$ is strictly pseudoconvex everywhere on $\partial\Omega_\eta$. Moreover, on $\D$,
\[
  \Delta\Psi_\eta(w_1) = \frac{2}{(1 - |w_1|^2)^2} + \frac{2\eta^2}{\bigl(|w_1 - \frac{1}{3}|^2 + \eta^2\bigr)^2} > 2.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\tilde{\rho}_\eta < 0$ implies $|w_1|^2 < 1$ and $\eta^2\|w'\|^2 < 1$, $\Omega_\eta$ is bounded. The positive factor $S(w_1) := \sqrt{|w_1 - \frac{1}{3}|^2 + \eta^2} \ge \eta > 0$ is real-analytic on $\C$, so $(w_1, w') \mapsto (w_1, S(w_1)w')$ has real-analytic inverse $(z_1, z') \mapsto (z_1, z'/S(z_1))$ and maps $\Omega_\eta$ bijectively onto $\{|z_1|^2 + \|z'\|^2 < 1\} = \B^n$.

(2) On $\{\tilde{\rho}_\eta = 0\}$: if $w' \neq 0$, then $\partial_{w'}\,\tilde{\rho}_\eta = \bar{w}'(|w_1 - \frac{1}{3}|^2 + \eta^2) \neq 0$; if $w' = 0$, then $|w_1| = 1$ and $\partial_{w_1}\tilde{\rho}_\eta = \bar{w}_1 \neq 0$.

(3) With the convention $(H_{\C}(\tilde{\rho}_\eta))_{ab} := \frac{\partial^2\tilde{\rho}_\eta}{\partial w_a \partial \bar{w}_b}$ and column vector $w' \in \C^{n-1}$, the complex Hessian of $\tilde{\rho}_\eta$ at any $(w_1, w') \in \C \times \C^{n-1}$ is the $n \times n$ Hermitian block matrix
\[
  H_{\C}(\tilde{\rho}_\eta) =
  \begin{pmatrix}
    1 + \|w'\|^2 & (\bar{w}_1 - \frac{1}{3})(w')^T \\
    (w_1 - \frac{1}{3})\overline{w'} & \bigl(|w_1 - \frac{1}{3}|^2 + \eta^2\bigr) I_{n-1}
  \end{pmatrix}.
\]
Its lower-right block $(|w_1 - \frac{1}{3}|^2 + \eta^2) I_{n-1} \succeq \eta^2 I_{n-1} \succ 0$ is positive definite, and its Schur complement in the $(1, 1)$ entry is
\[
  1 + \|w'\|^2 - \frac{|w_1 - \frac{1}{3}|^2 \|w'\|^2}{|w_1 - \frac{1}{3}|^2 + \eta^2}
  = 1 + \frac{\eta^2 \|w'\|^2}{|w_1 - \frac{1}{3}|^2 + \eta^2} \ge 1 > 0.
\]
Hence $H_{\C}(\tilde{\rho}_\eta) \succ 0$ everywhere on $\C^n$, so $\tilde{\rho}_\eta$ is globally strictly plurisubharmonic on $\C^n$ and $\Omega_\eta$ is smoothly bounded strictly pseudoconvex. Finally, direct differentiation gives $\Delta(-\frac{1}{2}\log(1-|w_1|^2)) = \frac{2}{(1-|w_1|^2)^2}$ and $\Delta(\frac{1}{2}\log(|w_1-\frac{1}{3}|^2 + \eta^2)) = \frac{2\eta^2}{(|w_1-\frac{1}{3}|^2+\eta^2)^2}$.
\end{proof}

\begin{lemma}[Exact Kiselman--Legendre duality and fixed-obstacle rescaling]
\label{lem:duality}
Let $g_{\Omega_\eta}(\cdot, 0)$ be the pluricomplex Green function of $\Omega_\eta$ with pole at $0 \in \Omega_\eta$. By $U(n-1)$-invariance of $\Omega_\eta$ and $0$, $g_{\Omega_\eta}((w_1, w'), 0) = u(w_1, \log\|w'\|)$ for a function $u(w_1, t)$ defined on $\widetilde{\Omega} := \{(w_1, t) \in \D \times \R : t < -\Psi_\eta(w_1)\}$, convex and non-decreasing in $t$. For every $\alpha \in (0, 1)$, set $s := \frac{1 - \alpha}{\alpha} \in (0, \infty)$ (equivalently $\alpha = \frac{1}{1+s}$) and define
\begin{align*}
  W_s(w_1) &:= \sup\Bigl\{ W \in \SH(\D) \;:\; W \le \Psi_\eta \text{ on } \D,\;\; W(w_1) \le s\log|w_1| + O(1) \text{ near } 0 \Bigr\}, \\
  v_\alpha(w_1) &:= \alpha\, W_{(1-\alpha)/\alpha}(w_1),
\end{align*}
with endpoint conventions $v_0(w_1) := \log|w_1|$ and $v_1(w_1) := \Psi_\eta(w_1)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For every $\alpha \in [0, 1]$ and $w_1 \in \D$, $v_\alpha \in \SH(\D)$ coincides identically with the partial Legendre transform $\hat{u}(w_1, \alpha) := \inf_{t < -\Psi_\eta(w_1)}(u(w_1, t) - \alpha t)$, and
\[
  u(w_1, t) \equiv \sup_{\alpha \in [0, 1]} \bigl(v_\alpha(w_1) + \alpha t\bigr) \qquad \forall (w_1, t) \in \widetilde{\Omega}.
\]
\item There exists a constant $C_2 > 0$ (depending only on $\eta$) such that $C_2\,\tilde{\rho}_\eta(w) \le g_{\Omega_\eta}(w, 0) \le 0$ on $\Omega_\eta \setminus B_{\C^n}(0, \frac{1}{4})$. In particular, $g_{\Omega_\eta}(w, 0) \to 0$ uniformly as $w \to \partial\Omega_\eta$, and $\lim_{t \to -\Psi_\eta(w_1)^-} u(w_1, t) = 0$ for all $w_1 \in \D$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove (2). Pick $C_1 > 0$ large enough that $\log\|w\| - C_1 < 0$ on $\Omega_\eta$. Since $\tilde{\rho}_\eta \le -c_0 < 0$ on $\overline{B_{\C^n}(0, \frac{1}{4})}$, choose $C_2 > 0$ large enough that $C_2\tilde{\rho}_\eta < \log\|w\| - C_1$ on $\partial B_{\C^n}(0, \frac{1}{4})$. By Proposition~\ref{prop:geom}(3), $\tilde{\rho}_\eta \in \PSH(\C^n)$, so the glued function $p(w) := \log\|w\| - C_1$ on $B_{\C^n}(0, \frac{1}{4})$ and $p(w) := \max(\log\|w\| - C_1,\, C_2\tilde{\rho}_\eta(w))$ on $\Omega_\eta \setminus B_{\C^n}(0, \frac{1}{4})$ is plurisubharmonic on $\Omega_\eta$, $\le 0$ on $\Omega_\eta$, and has pole $\log\|w\| + O(1)$ at $0$. Hence $p \le g_{\Omega_\eta}(\cdot, 0) \le 0$ on $\Omega_\eta$, proving (2).

We now prove (1). Both $\log|w_1|$ and $\log\|w'\| + \Psi_\eta(w_1)$ are plurisubharmonic on $\Omega_\eta$, $\le 0$ on $\Omega_\eta$, and $\le \log\|(w_1, w')\| + O(1)$ near $0$, so
\begin{equation}
\label{eq:u-lower}
  \max\bigl(\log|w_1|,\; t + \Psi_\eta(w_1)\bigr) \;\le\; u(w_1, t) \;\le\; 0 \qquad \forall (w_1, t) \in \widetilde{\Omega}.
\end{equation}
At $w_1 = 0$, the slice $\Omega_\eta \cap \{w_1 = 0\}$ is the $(n-1)$-ball $\{w' \in \C^{n-1} : \|w'\| < e^{-\Psi_\eta(0)}\}$, so restricting $g_{\Omega_\eta}(\cdot, 0)$ to that ball gives $u(0, t) \le t + \Psi_\eta(0)$; combined with~\eqref{eq:u-lower} this yields $u(0, t) = t + \Psi_\eta(0) = v_1(0) + t$, while $\hat{u}(0, \alpha) = -\infty = v_\alpha(0)$ for $\alpha \in [0, 1)$ and $\hat{u}(0, 1) = \Psi_\eta(0) = v_1(0)$, verifying (1) at $w_1 = 0$. Assume henceforth $w_1 \in \D \setminus \{0\}$.
In particular, $\hat{u}(w_1, 0) = \lim_{t \to -\infty} u(w_1, t) = \log|w_1| = v_0(w_1)$ (since $g_{\Omega_\eta}((w_1, 0), 0) \in \SH(\D)$ is $\le 0$ with pole $\log|w_1|$ at $0$), $\hat{u}(w_1, 1) = \Psi_\eta(w_1) = v_1(w_1)$, and for every $\alpha \in (0, 1)$,
\[
  \hat{u}(w_1, \alpha) \ge (1-\alpha)\log|w_1| + \alpha\Psi_\eta(w_1) > -\infty \qquad \forall w_1 \in \D \setminus \{0\}.
\]

\emph{Proof that $v_\alpha \le \hat{u}(\cdot, \alpha)$:} Fix $\alpha \in (0, 1)$. For any admissible $v \in \SH(\D)$ in the definition of $v_\alpha$, the function $v(w_1) - (1-\alpha)\log|w_1|$ is subharmonic on $B(0, \frac{1}{2}) \setminus \{0\}$ and bounded above near $0$, hence extends subharmonically across $0$ to $B(0, \frac{1}{2})$. By the maximum principle on $B(0, \frac{1}{2})$,
\[
  v(w_1) - (1-\alpha)\log|w_1| \;\le\; \max_{|\zeta| = 1/2}\bigl(\alpha\Psi_\eta(\zeta) - (1-\alpha)\log\tfrac{1}{2}\bigr) =: C_{\alpha,\eta} \qquad \forall w_1 \in B\bigl(0, \tfrac{1}{2}\bigr).
\]
Since $C_{\alpha,\eta}$ is independent of $v$ and $\alpha\Psi_\eta$ is continuous on $\D$, the upper semicontinuous regularization $v_\alpha^* \in \SH(\D)$ satisfies $v_\alpha^* \le \alpha\Psi_\eta$ on $\D$ and $v_\alpha^*(w_1) \le (1-\alpha)\log|w_1| + C_{\alpha,\eta}$ on $B(0, \frac{1}{2})$, so $v_\alpha^*$ is itself admissible and $v_\alpha = v_\alpha^* \in \SH(\D)$. Moreover, for every admissible $v$, the function $h(w_1, w') := v(w_1) + \alpha\log\|w'\|$ is plurisubharmonic on $\Omega_\eta$, satisfies $h < \alpha\Psi_\eta(w_1) + \alpha(-\Psi_\eta(w_1)) = 0$ on $\Omega_\eta$ (since $\log\|w'\| < -\Psi_\eta(w_1)$), and near $0$ satisfies $h(w_1, w') \le (1-\alpha)\log|w_1| + \alpha\log\|w'\| + C \le \log\max(|w_1|, \|w'\|) + C$. Hence $h \le g_{\Omega_\eta}(\cdot, 0)$, giving $v(w_1) \le u(w_1, t) - \alpha t$ for all $t < -\Psi_\eta(w_1)$. Taking $\inf_t$ and $\sup_v$ yields $v_\alpha \le \hat{u}(\cdot, \alpha)$.

\emph{Proof that $\hat{u}(\cdot, \alpha) \le v_\alpha$ and elimination of $\alpha > 1$:} Define the two-variable tube domain
\[
  T_\eta := \bigl\{(w_1, \xi) \in \D \times \C \;:\; \Re\xi + \Psi_\eta(w_1) < 0\bigr\} \subset \C^2,
\]
which is pseudoconvex (as a sublevel set of the continuous plurisubharmonic function $\Re\xi + \Psi_\eta(w_1)$ on $\D \times \C$) with connected convex tube fibers $\{\xi \in \C : \Re\xi < -\Psi_\eta(w_1)\}$. Since the holomorphic map $(w_1, \xi) \mapsto (w_1, e^\xi\mathbf{e})$ sends $T_\eta$ into $\Omega_\eta$, the pullback $(w_1, \xi) \mapsto g_{\Omega_\eta}((w_1, e^\xi\mathbf{e}), 0) - \alpha\Re\xi = u(w_1, \Re\xi) - \alpha\Re\xi$ is plurisubharmonic on $T_\eta$ and invariant under imaginary translations $\xi \mapsto \xi + iy$ for every $\alpha > 0$. By Kiselman's minimum principle~\cite{Kiselman1978} on $T_\eta$, its fiberwise infimum $w_1 \mapsto \hat{u}(w_1, \alpha) = \inf_{t < -\Psi_\eta(w_1)}(u(w_1, t) - \alpha t)$ is subharmonic on $\D$ for every $\alpha > 0$ (uniformly for all $n \ge 2$). Letting $t \to -\Psi_\eta(w_1)^-$ (where $u \to 0$ by (2)) gives $\hat{u}(w_1, \alpha) \le \alpha\Psi_\eta(w_1)$ on $\D$. For $\alpha \in (0, 1)$ and small $|w_1| > 0$, choosing $t = \log|w_1| < -\Psi_\eta(w_1)$ yields $\hat{u}(w_1, \alpha) \le u(w_1, \log|w_1|) - \alpha\log|w_1| \le (1-\alpha)\log|w_1| + C'$, so $\hat{u}(\cdot, \alpha)$ is admissible for $v_\alpha$, giving $\hat{u}(\cdot, \alpha) \le v_\alpha$. Thus $\hat{u}(\cdot, \alpha) \equiv v_\alpha$ on $[0, 1]$. For every $\alpha > 1$, $\hat{u}(w_1, \alpha) \le \alpha\Psi_\eta(w_1)$ and $t + \Psi_\eta(w_1) < 0$ inside $\widetilde{\Omega}$ give
\[
  \hat{u}(w_1, \alpha) + \alpha t \le \alpha\bigl(\Psi_\eta(w_1) + t\bigr) < \Psi_\eta(w_1) + t = v_1(w_1) + 1 \cdot t.
\]
Since $t \mapsto u(w_1, t)$ is convex, continuous, and non-decreasing on $(-\infty, -\Psi_\eta(w_1))$, Fenchel--Moreau duality gives $u(w_1, t) = \sup_{\alpha \ge 0}(\hat{u}(w_1, \alpha) + \alpha t) = \sup_{\alpha \in [0, 1]}(v_\alpha(w_1) + \alpha t)$.
\end{proof}

\begin{lemma}[Compact containment, connectedness, and exact sandwich inequality]
\label{lem:sandwich}
For each $s > 0$, define the non-coincidence set $\Omega_s := \{w_1 \in \D : W_s(w_1) < \Psi_\eta(w_1)\}$ and the coincidence set $K_s := \D \setminus \Omega_s = \{w_1 \in \D : W_s(w_1) = \Psi_\eta(w_1)\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{(Compact containment.)} For every $s > 0$, $\Omega_s \subseteq B\bigl(0, R_s\bigr) \Subset \D$, where $R_s := \sqrt{\frac{s}{1+s}}$.
\item \emph{(Monotonicity and connectedness.)} For $0 < s_1 < s_2$, $W_{s_2} \le W_{s_1}$ and $\Omega_{s_1} \subseteq \Omega_{s_2}$. Moreover, if $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$ (which holds unconditionally by~\cite{Blocki2000}, and trivially under $g_{\Omega_\eta}(\cdot, 0) \in C^2(\Omega_\eta \setminus \{0\})$), then $(s, w_1) \mapsto W_s(w_1)$ is jointly continuous on $(0, \infty) \times (\D \setminus \{0\})$, $\Omega_s$ is open and connected (the unique component containing $0$), and $W_s$ is harmonic on $\Omega_s \setminus \{0\}$.
\item \emph{(Exact zero-regularity sandwich inequality.)} Assuming $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$, for every $0 < s_1 < s_2$:
\begin{align}
  G_{\Omega_{s_2}}(w_1, 0) &\;\le\; \frac{W_{s_2}(w_1) - W_{s_1}(w_1)}{s_2 - s_1} && (\forall w_1 \in \Omega_{s_2} \setminus \{0\}), \label{eq:sandwich-lo} \\
  \frac{W_{s_2}(w_1) - W_{s_1}(w_1)}{s_2 - s_1} &\;\le\; G_{\Omega_{s_1}}(w_1, 0) \;<\; 0 && (\forall w_1 \in \Omega_{s_1} \setminus \{0\}). \label{eq:sandwich-hi}
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Set $R_s := \sqrt{\frac{s}{1+s}} \in (0, 1)$, and define
\[
  h_s(z) := \frac{1}{2}\log\!\left(\left|z - \tfrac{1}{3}\right|^2 + \eta^2\right) +
  \begin{cases}
    -\frac{1}{2}\log(1 - |z|^2), & R_s \le |z| < 1, \\
    -\frac{1}{2}\log(1 - R_s^2) + s\log\frac{|z|}{R_s}, & |z| < R_s.
  \end{cases}
\]
The first term is subharmonic on $\D$. For the second term, the radial derivative of $-\frac{1}{2}\log(1 - r^2)$ at $r = R_s$ is $\frac{R_s}{1 - R_s^2} = \frac{s}{R_s}$, matching the radial derivative of $s\log(r/R_s)$ at $r = R_s$, so the second term is $C^1$ across $|z| = R_s$, harmonic on $\{0 < |z| < R_s\}$, and strictly subharmonic on $\{R_s < |z| < 1\}$, hence subharmonic on $\D$. Since $r \mapsto -\frac{1}{2}\log(1 - r^2) - s\log r$ is strictly convex in $\log r$ with unique minimum at $r = R_s$, we have $h_s \le \Psi_\eta$ everywhere on $\D$, with equality on $\{R_s \le |z| < 1\}$ and pole $s\log|z| + O(1)$ at $0$. Thus $h_s$ is admissible for $W_s$, so $W_s \ge h_s$ and $\Omega_s \subseteq B(0, R_s) \Subset \D$.

(2) For $s_1 < s_2$, every competitor for $W_{s_2}$ satisfies $W(z) \le s_2\log|z| + O(1) \le s_1\log|z| + O(1)$ near $0$, so $W_{s_2} \le W_{s_1}$ and $\Omega_{s_1} \subseteq \Omega_{s_2}$. Assume $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$. Together with Lemma~\ref{lem:duality}(2), $u(w_1, t)$ is jointly continuous on $\{(w_1, t) \in (\D \setminus \{0\}) \times \R : t \le -\Psi_\eta(w_1)\}$. Fix any compact $K \Subset \D \setminus \{0\}$ and $[\alpha_1, \alpha_2] \subset (0, 1)$. For $t \le 0$,~\eqref{eq:u-lower} gives $u(w_1, t) - \alpha t \ge \log|w_1| - \alpha_1 t \to +\infty$ uniformly on $K \times [\alpha_1, \alpha_2]$ as $t \to -\infty$, so there exists $T_0 < \min\bigl(0,\, \min_K(-\Psi_\eta)\bigr)$ such that
\[
  v_\alpha(w_1) = \min_{t \in [T_0,\, -\Psi_\eta(w_1)]} \bigl(u(w_1, t) - \alpha t\bigr) \qquad \forall (\alpha, w_1) \in [\alpha_1, \alpha_2] \times K.
\]
The minimum of a jointly continuous function over a continuously varying compact interval is jointly continuous (Berge's maximum theorem), so $(s, w_1) \mapsto W_s(w_1) = (1+s)v_{1/(1+s)}(w_1)$ is jointly continuous on $(0, \infty) \times (\D \setminus \{0\})$. Since $W_s(z) \le s\log|z| + O(1) \to -\infty$ as $z \to 0$, $\Omega_s$ contains a small disc $B(0, \varepsilon)$ around $0$ and is open in $\D$. By standard Perron balayage on small discs $D \Subset \Omega_s \setminus \{0\}$ (where $\max_{\partial D} W_s < \min_{\overline{D}} \Psi_\eta$ by continuity), $W_s$ is harmonic on $\Omega_s \setminus \{0\}$. If $\Omega_s$ had a connected component $U$ not containing $0$, then $0 \notin \overline{U}$ (since $B(0, \varepsilon) \subset \Omega_s$), so $W_s$ would be continuous on $\overline{U} \Subset \D$, harmonic on $U$, and equal to $\Psi_\eta$ on $\partial U$; since $\Psi_\eta$ is strictly subharmonic, the maximum principle gives $W_s > \Psi_\eta$ on $U$, contradicting $W_s < \Psi_\eta$ on $\Omega_s$. Thus $\Omega_s$ is connected and contains $0$.

(3) Fix $0 < s_1 < s_2$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Proof of~\eqref{eq:sandwich-hi} on $\Omega_{s_1} \setminus \{0\}$:} Let $f_1 := W_{s_2} - W_{s_1} - (s_2 - s_1) G_{\Omega_{s_1}}(\cdot, 0)$ on $\Omega_{s_1} \setminus \{0\}$. Since $W_{s_1}$ and $G_{\Omega_{s_1}}(\cdot, 0)$ are harmonic on $\Omega_{s_1} \setminus \{0\}$ while $W_{s_2}$ is subharmonic, $f_1$ is subharmonic on $\Omega_{s_1} \setminus \{0\}$. Since $W_{s_1}(z) \ge h_{s_1}(z) = s_1\log|z| + O(1)$ by part~(1), the $(s_2 - s_1)\log|z|$ poles cancel near $0$, so $f_1$ is bounded above near $0$ and extends subharmonically across $0$ to $\Omega_{s_1}$. Since $\Omega_{s_1} \subseteq B(0, R_{s_1}) \Subset \D$, domain monotonicity gives $G_{\Omega_{s_1}}(z, 0) \ge \log(|z|/R_{s_1})$, so $f_1$ is bounded above on $\Omega_{s_1}$. At every Dirichlet-regular boundary point $\zeta \in \partial\Omega_{s_1}$ (i.e., outside a polar set by Kellogg's theorem~\cite{Ransford1995}), $G_{\Omega_{s_1}}(z, 0) \to 0$ while $W_{s_2}(z) - W_{s_1}(z) \to W_{s_2}(\zeta) - \Psi_\eta(\zeta) \le 0$. By the Extended Maximum Principle for bounded-above subharmonic functions, $f_1 \le 0$ on $\Omega_{s_1}$.
\item \emph{Proof of~\eqref{eq:sandwich-lo} on $\Omega_{s_2} \setminus \{0\}$:} Let $f_2 := W_{s_2} - W_{s_1} - (s_2 - s_1) G_{\Omega_{s_2}}(\cdot, 0)$ on $\Omega_{s_2} \setminus \{0\}$. Here $W_{s_2}$ and $G_{\Omega_{s_2}}(\cdot, 0)$ are harmonic while $W_{s_1}$ is subharmonic, so $f_2$ is superharmonic on $\Omega_{s_2} \setminus \{0\}$. Since $W_{s_2}(z) \ge h_{s_2}(z) = s_2\log|z| + O(1)$ by part~(1), the poles cancel near $0$, so $f_2$ is bounded below near $0$ and extends superharmonically across $0$ to $\Omega_{s_2}$. Since $\overline{\Omega_{s_2}} \Subset \D$ and $G_{\Omega_{s_2}} < 0$, $f_2$ is bounded below on $\Omega_{s_2}$, and at every regular $\zeta \in \partial\Omega_{s_2}$, $G_{\Omega_{s_2}}(z, 0) \to 0$ while $W_{s_2}(z) - W_{s_1}(z) \to \Psi_\eta(\zeta) - W_{s_1}(\zeta) \ge 0$. By the Extended Minimum Principle for bounded-below superharmonic functions, $f_2 \ge 0$ on $\Omega_{s_2}$. \qedhere
\end{itemize}
\end{proof}

\section{Coincidence-island nucleation and proof of \texorpdfstring{Theorem~\ref{thm:main}}{Theorem 1.1}}
\label{sec:mainproof}

Figure~\ref{fig:island} illustrates the planar geometry driving Theorem~\ref{thm:main}: inside the separating disc $B := B(\frac{1}{3}, \frac{1}{6})$, the smooth logarithmic well of $\Psi_\eta$ forces a unique isolated coincidence point $I_{s_0} = \{q_*\}$ to nucleate at $s = s_0$, expanding into a compact coincidence island $I_{s_0-\delta} \Subset B$ for $s < s_0$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, font=\footnotesize]

\node[anchor=west, font=\small\bfseries] at (-3.05, 3.45) {(a) Base disc $\mathbb{D}$: island nucleation};

\begin{scope}[shift={(0,0)}, scale=2.75]
  \fill[gray!28, even odd rule] (0,0) circle (1.0) (0,0) circle (0.94);
  \fill[blue!6] (0,0) circle (0.94);

  \draw[black, line width=1.0pt] (0,0) circle (1.0);
  \draw[blue!55!black, dashed, line width=0.75pt] (0,0) circle (0.9375);

  \fill[yellow!16] (0.3333, 0) circle (0.1667);
  \draw[teal!70!black, line width=1.1pt] (0.3333, 0) circle (0.1667);

  \fill[red!30, draw=red!78!black, line width=1.0pt]
    (0.360, 0) ellipse (0.068 and 0.038);
  \fill[pattern=north east lines, pattern color=red!65]
    (0.360, 0) ellipse (0.068 and 0.038);

  \fill[red!85!black] (0.3333, 0) circle (0.017);

  \fill[black] (0, 0) circle (0.022);
  \node[font=\scriptsize\bfseries, anchor=south, align=center] at (-0.04, 0.04) {$0$\\[-2pt]\tiny(pole)};

  \fill[blue!75!black] (-0.3333, 0) circle (0.020);
  \node[font=\scriptsize, text=blue!75!black, anchor=north] at (-0.3333, -0.05) {$w_1 = -\tfrac{1}{3}$};

  \node[font=\scriptsize\bfseries, text=teal!70!black, anchor=south] at (0.3333, 0.25) {$\Gamma = \partial B(\tfrac{1}{3}, \tfrac{1}{6})$};
  \draw[-{Stealth[length=4pt]}, teal!70!black, line width=0.65pt] (0.3333, 0.255) -- (0.3333, 0.174);

  \node[font=\scriptsize\bfseries, text=red!80!black, anchor=north west] at (0.26, -0.27) {$I_{s_0-\delta} \Subset B$};
  \draw[-{Stealth[length=4pt]}, red!80!black, line width=0.65pt] (0.39, -0.25) -- (0.375, -0.046);

  \node[font=\scriptsize\bfseries, text=red!85!black, anchor=north east] at (0.14, -0.36) {$I_{s_0} = \{q_*\}$};
  \draw[-{Stealth[length=4pt]}, red!85!black, line width=0.65pt] (0.13, -0.34) -- (0.324, -0.022);

  \node[font=\scriptsize, text=blue!65!black] at (-0.30, 0.48) {$\Omega_s = \{W_s < \Psi_\eta\}$};

  \node[font=\scriptsize, text=gray!45!black, anchor=west] at (0.70, 0.85) {$K_s \setminus B$};
  \draw[-{Stealth[length=4pt]}, gray!50!black, line width=0.6pt] (0.72, 0.82) -- (0.68, 0.70);

  \node[font=\scriptsize, text=blue!55!black, anchor=east] at (-0.62, -0.82) {$|w_1| = \tfrac{15}{16}$};
  \draw[-{Stealth[length=4pt]}, blue!55!black, line width=0.6pt] (-0.64, -0.78) -- (-0.66, -0.66);

  \node[font=\scriptsize, anchor=west] at (0.85, -0.68) {$\partial\mathbb{D}$};
\end{scope}

\begin{scope}[shift={(3.75, -2.10)}, xscale=9.20, yscale=3.20]
  \node[anchor=south, font=\small\bfseries] at (0.55, 1.66) {(b) Obstacle gap $F_s = \Psi_\eta - W_s$ ($\eta = 0.008$)};
  \foreach \y in {0.5, 1.0} {
    \draw[gray!28, very thin] (0.14, \y) -- (0.96, \y);
  }
  \fill[yellow!18] (0.1667, 0.0) rectangle (0.50, 1.50);
  \draw[teal!70!black, dotted, line width=0.85pt] (0.1667, 0.0) -- (0.1667, 1.50) (0.50, 0.0) -- (0.50, 1.50);

  \fill[gray!18] (\figTwoBOutSub, 0.0) rectangle (0.96, 1.50);

  \begin{scope}
    \clip (0.14, -0.02) rectangle (0.96, 1.50);
    \draw[blue!75!black, densely dashed, line width=1.25pt] plot coordinates {\figTwoBFZero};
    \draw[red!78!black, line width=1.30pt] plot coordinates {\figTwoBFSub};
  \end{scope}

  \draw[red!88!black, line width=3.2pt] (\figTwoBIslMin, 0.0) -- (\figTwoBIslMax, 0.0);
  \fill[blue!75!black] (0.3333, 0.0) circle (0.0048 and 0.014);

  \draw[{Stealth[length=3.5pt]}-{Stealth[length=3.5pt]}, teal!70!black, line width=0.85pt] (0.50, 0.015) -- (0.50, 0.245);

  \draw[black, line width=0.85pt] (0.14, 0.0) rectangle (0.96, 1.50);
  \foreach \x/\lbl in {0.1667/{$\tfrac{1}{6}$}, 0.3333/{$\tfrac{1}{3}$}, 0.50/{$\tfrac{1}{2}$}, 0.70/{$0.7$}, 0.90/{$0.9$}} {
    \draw (\x, 0.0) -- (\x, -0.035);
    \node[font=\scriptsize, anchor=north] at (\x, -0.045) {\lbl};
  }
  \foreach \y/\lbl in {0/{$0$}, 0.5/{$0.5$}, 1.0/{$1.0$}, 1.5/{$1.5$}} {
    \draw (0.14, \y) -- (0.128, \y);
    \node[font=\scriptsize, anchor=east] at (0.125, \y) {\lbl};
  }
  \node[font=\scriptsize, anchor=north] at (0.55, -0.20) {$x = \operatorname{Re} w_1$ \;(coincidence $K_s \Leftrightarrow F_s = 0$)};

  \node[font=\scriptsize\bfseries, text=teal!70!black, anchor=south] at (0.3333, 1.505) {$B \cap \mathbb{R} = (\tfrac{1}{6}, \tfrac{1}{2})$};
  \node[font=\scriptsize\bfseries, text=blue!75!black, anchor=west, align=left] at (0.520, 1.19) {$F_{s_0}$ (touches\\[-1pt]$0$ only at $q_*$)};
  \draw[-{Stealth[length=4pt]}, blue!75!black, line width=0.65pt] (0.535, 1.12) -- (0.495, 1.05);

  \node[font=\scriptsize\bfseries, text=red!78!black, anchor=east] at (0.476, 0.445) {$F_{s_0-\delta}$};
  \draw[-{Stealth[length=4pt]}, red!78!black, line width=0.65pt] (0.435, 0.405) -- (0.418, 0.312);

  \node[font=\tiny\bfseries, text=teal!70!black, align=left, anchor=west] at (0.506, 0.425)
    {strict\\[-0.5pt]gap at\\[1.5pt]$x\!=\!\tfrac{1}{2}$};
  \draw[-{Stealth[length=3.5pt]}, teal!70!black, line width=0.6pt] (0.518, 0.285) -- (0.504, 0.165);

  \node[font=\tiny\bfseries, text=red!85!black, anchor=west, fill=yellow!18, inner sep=1pt] at (0.362, 0.65) {$I_{s_0-\delta}\!\Subset\!B$};
  \draw[-{Stealth[length=3.5pt]}, red!85!black, line width=0.65pt] (0.390, 0.60) -- (0.338, 0.045);

  \node[font=\scriptsize, text=gray!45!black, align=center] at (0.865, 0.78) {outer\\[-1pt]collar\\[-1pt]$K_{s_0-\delta}\!\setminus\! B$};
\end{scope}

\end{tikzpicture}%
}
\caption{Coincidence-island nucleation in the 2D Kiselman--Legendre obstacle family for $\Omega_\eta$. (a)~In the base disc $\D$, for $s \ge 50$ the circle $\Gamma = \partial B(\frac{1}{3}, \frac{1}{6}) \subset \Omega_s$ strictly separates the outer coincidence collar $K_s \setminus B$ from $B$; as $s$ decreases through $s_0$, a unique isolated point $I_{s_0} = \{q_*\}$ nucleates and expands into a compact island $I_{s_0-\delta} \Subset B$ (with a representative test point $w_1 = -\frac{1}{3} \in \Omega_s \setminus \{0\}$ marked in blue). (b)~Illustrative real-axis obstacle gap $F_s(x) := \Psi_\eta(x) - W_s(x) \ge 0$ at $\eta = 0.008$: $F_{s_0}$ (dashed blue) touches $0$ solely at $q_* \approx \frac{1}{3}$, while $F_{s_0-\delta}$ (solid red) vanishes across the compact island $I_{s_0-\delta} \Subset B$ and rises strictly above $0$ across $x = \frac{1}{2}$ ($\Gamma \subset \Omega_s$) before meeting the outer collar $K_{s_0-\delta} \setminus B$. Theorem~\ref{thm:main} proves exact island nucleation and separation for every $0 < \eta \le e^{-100}$.}
\label{fig:island}
\end{figure}

\begin{lemma}[Uniform barriers and critical island nucleation parameter $s_0$]
\label{lem:nucleation}
Let $B := B(\frac{1}{3}, \frac{1}{6})$ with boundary circle $\Gamma := \partial B = \{|z - \frac{1}{3}| = \frac{1}{6}\}$ (so $|z| \in [\frac{1}{6}, \frac{1}{2}]$ on $\overline{B}$). Assume $0 < \eta \le e^{-100}$ (so $L := \log(1/\eta) \ge 100$) and $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{(Uniform upper barriers and island separation.)} For every $s > 0$,
\[
  W_s(z) \le 1.45 + s\log\!\left(\frac{16|z|}{15}\right) \quad \left(|z| \le \tfrac{15}{16}\right),
  \qquad
  W_s(z) \le 1.67 + s\log\!\left(\frac{32|z|}{31}\right) \quad \left(|z| \le \tfrac{31}{32}\right).
\]
In particular, for every $s \ge 50$,
\[
  \overline{B\!\left(0,\, \tfrac{15}{16}\right)} \setminus B \;\subset\; \Omega_s,
\]
so $\Gamma \subset \Omega_s$ strictly separates $K_s \cap B$ from $K_s \setminus B$.
\item \emph{(Global lower competitor.)} For every $s > 0$ and $z \in \D \setminus \{0\}$, $W_s(z) \ge s\log|z| + \frac{1}{2}\log(|z - \frac{1}{3}|^2 + \eta^2)$.
\item \emph{(Critical nucleation parameter $s_0$.)} The critical parameter
\[
  s_0 := \sup\bigl\{ s \ge 50 \;:\; K_s \cap \overline{B} \neq \emptyset \bigr\}
\]
satisfies $50 < 0.558 L - 2 \le s_0 \le 1.6 L + 3 < 2 L$. Moreover, $W_{s_0}$ is harmonic on $B(0, \frac{15}{16}) \setminus \{0\}$, and the nucleation set $I_{s_0} := K_{s_0} \cap \overline{B} \subset B$ is nonempty and compact.
\item \emph{(Uniqueness and nondegeneracy of $I_{s_0}$.)} For all $0 < \eta \le e^{-100}$, $I_{s_0} = \{q_*\}$ is a single isolated point with $|q_* - \frac{1}{3}| \le 146\,\eta^2 L < \frac{\eta}{2}$. Consequently, putting $\Omega_{s_0}^{\mathrm{ext}} := \Omega_{s_0} \cup \{q_*\}$, we have $G_{\Omega_{s_0}}(\cdot, 0) \equiv G_{\Omega_{s_0}^{\mathrm{ext}}}(\cdot, 0)$ on $\Omega_{s_0}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\eta \le e^{-100} < \frac{1}{10}$, on $|z| = \frac{15}{16}$ we have $|z - \frac{1}{3}|^2 + \eta^2 \le (\frac{15}{16} + \frac{1}{3})^2 + \frac{1}{100} < 1.63$ and $1 - (\frac{15}{16})^2 = \frac{31}{256}$, so $\Psi_\eta(z) \le -\frac{1}{2}\log\frac{31}{256} + \frac{1}{2}\log 1.63 < 1.31 < 1.45$. Applying the maximum principle to the subharmonic function $W_s(z) - s\log(\frac{16|z|}{15})$ on $B(0, \frac{15}{16})$ yields the first bound. Similarly, on $|z| = \frac{31}{32}$, $|z - \frac{1}{3}|^2 + \eta^2 \le (\frac{31}{32} + \frac{1}{3})^2 + \frac{1}{100} < 1.71$ and $1 - (\frac{31}{32})^2 = \frac{63}{1024}$, so $\Psi_\eta(z) \le -\frac{1}{2}\log\frac{63}{1024} + \frac{1}{2}\log 1.71 < 1.665 < 1.67$, giving the second bound. Now let $s \ge 50$ and $z \in \overline{B(0, \frac{15}{16})} \setminus B$ (so $|z - \frac{1}{3}| \ge \frac{1}{6}$):
\begin{itemize}[leftmargin=1.5em]
\item If $|z| \le 0.90$, then $W_s(z) \le W_{50}(z) \le 1.67 + 50\log(\frac{32 \cdot 0.90}{31}) < 1.67 - 3.67 = -2.00 < -1.80 < \log\frac{1}{6} \le \Psi_\eta(z)$.
\item If $0.90 \le |z| \le \frac{15}{16}$, then $|z - \frac{1}{3}| \ge 0.90 - \frac{1}{3} = \frac{17}{30}$ and $1 - |z|^2 \le 0.19$, so $\Psi_\eta(z) \ge -\frac{1}{2}\log(0.19) + \log\frac{17}{30} > 0.83 - 0.57 = 0.26 > 0.04 > 1.67 + 50\log\frac{30}{31} \ge W_{50}(z) \ge W_s(z)$.
\end{itemize}
Hence $\overline{B(0, \frac{15}{16})} \setminus B \subset \Omega_s$ for all $s \ge 50$.

(2) The function $v_{\mathrm{comp}}(z) := s\log|z| + \frac{1}{2}\log(|z - \frac{1}{3}|^2 + \eta^2) \in \SH(\D)$ satisfies $v_{\mathrm{comp}}(z) - \Psi_\eta(z) = s\log|z| + \frac{1}{2}\log(1 - |z|^2) \le 0$ on $\D$ and has pole $s\log|z| + O(1)$ at $0$, so $W_s \ge v_{\mathrm{comp}}$.

(3) At $s = 50$, on $\Gamma$ we have $|z| \ge \frac{1}{6}$ and $|z - \frac{1}{3}| = \frac{1}{6}$, so by (2), $W_{50}(z) \ge 51\log\frac{1}{6} > -91.4$. Meanwhile $\Psi_\eta(\frac{1}{3}) = -\frac{1}{2}\log\frac{8}{9} + \log\eta < 0.06 - L \le -99.94 < -91.4$. Thus $W_{50}$ cannot be harmonic on $B$ (by the minimum principle), so $K_{50} \cap B \neq \emptyset$. At $s = 2L$, on $\overline{B}$ ($|z| \le \frac{1}{2}$, $\log\frac{8}{15} < -0.628$), part (1) gives $W_s(z) \le 1.45 - 1.256 L < -L \le \Psi_\eta(z)$, so $K_s \cap \overline{B} = \emptyset$. Therefore $s_0 \in [50, 2L)$. For every $s > s_0$, $K_s \cap \overline{B} = \emptyset$ and (1) gives $B(0, \frac{15}{16}) \subset \Omega_s$, so $W_s$ is harmonic on $B(0, \frac{15}{16}) \setminus \{0\}$. Letting $s \searrow s_0$, since $W_s \nearrow W_{s_0}$ locally uniformly on $\D \setminus \{0\}$ (Lemma~\ref{lem:sandwich}(2)), $W_{s_0}$ is harmonic on $B(0, \frac{15}{16}) \setminus \{0\}$. By compactness and monotonicity of $K_s$, $I_{s_0} = \bigcap_{s < s_0}(K_s \cap \overline{B}) \subset B$ is nonempty (and disjoint from $\Gamma$ by (1)). On $\Gamma$, $W_{s_0} \ge (s_0 + 1)\log\frac{1}{6}$; by the minimum principle on $B$, $(s_0 + 1)\log\frac{1}{6} \le W_{s_0}(\frac{1}{3}) \le \Psi_\eta(\frac{1}{3}) < 0.06 - L$, giving $s_0 \ge \frac{L - 0.06}{\log 6} - 1 \ge 0.558 L - 2$. At any $q_* \in I_{s_0}$, $-L \le \Psi_\eta(q_*) = W_{s_0}(q_*) \le 1.45 - 0.628 s_0$, giving $s_0 \le \frac{L + 1.45}{0.628} \le 1.6 L + 3$.

(4) On $\Gamma$, $-(s_0 + 1)\log 6 \le W_{s_0} \le 1.45 - 0.628 s_0 < 0$; using $s_0 \le 1.6 L + 3$ and $L \ge 100$, $(s_0 + 1)\log 6 \le (1.6 L + 4)(1.7918) < 2.94 L < 3L$, so by the maximum and minimum principles $|W_{s_0}| \le 3L$ everywhere on $B = B(\frac{1}{3}, \frac{1}{6})$. For every $z_0 \in B(\frac{1}{3}, \frac{1}{12})$, the closed disc $\overline{B(z_0, \rho)}$ with $\rho = \frac{1}{12}$ lies in $B$; representing $W_{s_0}(z_0 + w) = \Re f(w)$ via the Schwarz integral $f(w) = \frac{1}{2\pi}\int_0^{2\pi} \frac{\rho e^{i\theta} + w}{\rho e^{i\theta} - w} W_{s_0}(z_0 + \rho e^{i\theta})\,d\theta$ yields $|f'(0)| \le \frac{2(3L)}{\rho} = 72 L$ and $|f''(0)| \le \frac{4(3L)}{\rho^2} = 1728 L$. Since $W_{s_0}$ is harmonic, $|\nabla W_{s_0}(z_0)| = |f'(0)|$ and $\|D^2 W_{s_0}(z_0)\|_{\mathrm{op}} = |f''(0)|$, so
\[
  |\nabla W_{s_0}(z)| \le 72 L, \qquad \|D^2 W_{s_0}(z)\|_{\mathrm{op}} \le 1728 L \qquad \forall z \in B\!\left(\tfrac{1}{3}, \tfrac{1}{12}\right).
\]
By (1) and (3), every $z \in \overline{B}$ satisfies $W_{s_0}(z) \le 1.45 - 0.628(0.558 L - 2) \le 3 - 0.35 L$. Let $q_* \in I_{s_0}$ be any zero of $F := \Psi_\eta - W_{s_0} \ge 0$ in $B$, and set $d := |q_* - \frac{1}{3}|$. Since $\log d \le \Psi_\eta(q_*) = W_{s_0}(q_*) \le 3 - 0.35 L$, for all $L \ge 100$ we have $d \le e^{3 - 0.35 L} \le e^{-32} < \frac{1}{12}$ (hence $q_* \in B(\frac{1}{3}, \frac{1}{12})$ and $|q_*| < \frac{5}{12}$, so $\frac{|q_*|}{1 - |q_*|^2} < \frac{60}{119} < 1 \le L$). Because $q_*$ is an interior minimum of $F \ge 0$, $\nabla\Psi_\eta(q_*) = \nabla W_{s_0}(q_*)$, yielding
\[
  \frac{d}{d^2 + \eta^2} \le |\nabla W_{s_0}(q_*)| + \frac{|q_*|}{1 - |q_*|^2} \le 72 L + 1 \le 73 L =: C_4 L \qquad (C_4 = 73).
\]
For all $L \ge 100$, $2 C_4 L\, d \le 146 L\, e^{3 - 0.35 L} \le 14600\, e^{-32} < 1$, so $C_4 L d^2 < \frac{1}{2} d$; multiplying $\frac{d}{d^2 + \eta^2} \le C_4 L$ by $d^2 + \eta^2$ gives $\frac{1}{2} d < C_4 L \eta^2$, i.e., $d < 2 C_4 \eta^2 L = 146\,\eta^2 L < \frac{\eta}{2}$ (since $292 L e^{-L} \le 29200\, e^{-100} < 1$ for $L \ge 100$). Finally, on the entire disc $|z - \frac{1}{3}| \le \frac{\eta}{2} < \frac{1}{12}$, direct computation of the eigenvalues of $D^2(\frac{1}{2}\log(r^2 + \eta^2))$ gives $\frac{\eta^2 - r^2}{(r^2 + \eta^2)^2} \ge \frac{3/4}{(5/4)^2}\eta^{-2} = \frac{12}{25\eta^2}$ (and $D^2(-\frac{1}{2}\log(1-|z|^2)) \succ 0$), so for all $L \ge 100$ (using $1728 L e^{-2L} \le 172800\, e^{-200} < \frac{11}{75} = \frac{12}{25} - \frac{1}{3}$):
\[
  D^2 F(z) = D^2\Psi_\eta(z) - D^2 W_{s_0}(z) \;\succeq\; \left(\frac{12}{25\eta^2} - 1728 L\right) I_2 \;\succeq\; \frac{1}{3\eta^2} I_2 \succ 0 \qquad \left(\left|z - \tfrac{1}{3}\right| \le \tfrac{\eta}{2}\right).
\]
Hence $F$ is strictly convex on $|z - \frac{1}{3}| \le \frac{\eta}{2}$ and strictly positive on $\overline{B} \setminus B(\frac{1}{3}, \frac{\eta}{2})$, proving $I_{s_0} = \{q_*\}$ is a unique isolated point. Because a single point is polar in $\C$, $G_{\Omega_{s_0}}(\cdot, 0) \equiv G_{\Omega_{s_0}^{\mathrm{ext}}}(\cdot, 0)$ on $\Omega_{s_0}$.
\end{proof}

\begin{lemma}[Left derivative lower bound via explicit global dilation competitor]
\label{lem:dilation}
Assume $0 < \eta \le e^{-100}$ and $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$. There exists $\delta_1 > 0$ such that for all $\delta \in (0, \delta_1)$,
\[
  \Omega_{s_0 + \delta} \;\subseteq\; \frac{1}{1 - \delta}\,\Omega_{s_0}^{\mathrm{ext}} \;\Subset\; \D.
\]
Consequently, for every fixed $w_1 \in \Omega_{s_0}^{\mathrm{ext}} \setminus \{0\}$, setting $M(w_1) := 1 + \bigl|r\partial_r G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)\bigr| < \infty$, we have for all sufficiently small $\delta > 0$:
\[
  0 \;\le\; \frac{G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) - G_{\Omega_{s_0 + \delta}}(w_1, 0)}{\delta} \;\le\; M(w_1).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sandwich}(1), $\Omega_{s_0}^{\mathrm{ext}} \subseteq B(0, \sqrt{\frac{s_0}{1+s_0}}) \Subset \D$, so setting $\lambda := 1 - \delta$ we have $\lambda^{-1}\Omega_{s_0}^{\mathrm{ext}} \Subset \D$ for all $\delta \in (0, 1 - \sqrt{\frac{s_0}{1+s_0}})$. Define
\begin{align*}
  U_1(z) &:= W_{s_0}(z) + \delta\log|z| - \delta && (z \in \D), \\
  U_2(z) &:= \Psi_\eta(z) + \frac{s_0 + \delta}{s_0}\Bigl(W_{s_0}(\lambda z) - \Psi_\eta(\lambda z)\Bigr) && \bigl(\tfrac{3}{4} \le |z| < 1\bigr).
\end{align*}
We verify four elementary properties for small $\delta \in (0, \frac{1}{10})$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $U_1 \in \SH(\D)$, $U_1 \le \Psi_\eta$ (since $\log|z| - 1 < 0$), and $U_1(z) = (s_0 + \delta)\log|z| + O(1)$ near $0$.
\item On $\{\frac{3}{4} < |z| < 1\}$: $U_2 \le \Psi_\eta$ (since $W_{s_0} \le \Psi_\eta$), with $U_2(z) = \Psi_\eta(z)$ whenever $\lambda z \in K_{s_0}$---in particular on all of $\D \setminus \lambda^{-1}\Omega_{s_0}^{\mathrm{ext}}$. Write $\Delta\Psi_\eta(z) = f_1(|z|) + f_2(z)$, where $f_1(r) = \frac{2}{(1-r^2)^2}$ is strictly increasing on $[0, 1)$ with $f_1(\frac{3}{4}) = \frac{512}{49} > 10.4$, and $f_2(z) = \frac{2\eta^2}{(|z - \frac{1}{3}|^2 + \eta^2)^2} > 0$ satisfies $|\nabla f_2(\zeta)| \le \frac{8\eta^2|\zeta - \frac{1}{3}|}{(|\zeta - \frac{1}{3}|^2)^3} \le 8 \cdot 3^5 \eta^2 = 1944\eta^2$ on $\{|\zeta| \ge \frac{2}{3}\}$ (since $|\zeta - \frac{1}{3}| \ge \frac{1}{3}$). For $\delta \in (0, \frac{1}{10})$ and $|z| \ge \frac{3}{4}$, the segment $[\lambda z, z]$ lies in $\{|\zeta| \ge \frac{2}{3}\}$, and since $s_0 > 50$, $\gamma := \lambda^2 \frac{s_0+\delta}{s_0} = (1-\delta)^2(1+\frac{\delta}{s_0}) \le 1 - \frac{3}{2}\delta < 1$. Using $\Delta(W_{s_0}(\lambda z)) \ge 0$, $f_1(\lambda|z|) \le f_1(|z|)$, and $f_2(z) - \gamma f_2(\lambda z) = (f_2(z) - f_2(\lambda z)) + (1-\gamma)f_2(\lambda z) \ge -1944\eta^2|z - \lambda z| \ge -1944\eta^2\delta$:
\[
  \Delta U_2(z) \ge \Delta\Psi_\eta(z) - \gamma\,\Delta\Psi_\eta(\lambda z) \ge \frac{3}{2}\delta\,f_1\!\left(\tfrac{3}{4}\right) - 1944\eta^2\delta > 15\delta > 0
\]
in the sense of distributions on $\{\frac{3}{4} < |z| < 1\}$. Thus $U_2 \in \SH(\{\frac{3}{4} < |z| < 1\})$.
\item \emph{Strict gluing inequality $U_1(z) > U_2(z)$ on $|z| = \frac{3}{4}$:} By Lemma~\ref{lem:nucleation}(3), $h(z) := W_{s_0}(z) - s_0\log|z|$ is harmonic on $B(0, \frac{15}{16})$. On $|z| = \frac{15}{16}$, Lemma~\ref{lem:nucleation}(1)--(2) gives $\log\frac{29}{48} \le h(z) \le 1.45 + s_0\log\frac{16}{15} < 1.45 + 0.065 s_0$ (with $\log\frac{29}{48} > -0.51 > -0.70$), so $\osc_{B(0, 15/16)}(h) \le 2.15 + 0.065 s_0$. For any harmonic function $H$ on $\D$ shifted to $|H| \le M := \frac{1}{2}\osc(H)$, differentiating the Poisson integral at $0$ gives $|\partial_x H(0)| = \bigl|\frac{1}{\pi}\int_0^{2\pi} \cos\theta\, H(e^{i\theta})\,d\theta\bigr| \le \frac{4M}{\pi} = \frac{2}{\pi}\osc(H)$, and hence by rotational invariance $|\nabla H(0)| \le \frac{2}{\pi}\osc(H)$. Pulling back $h$ via a disc automorphism $\phi_z : \D \to B(0, R)$ with $\phi_z(0) = z$ and $|\phi_z'(0)| = \frac{R^2 - |z|^2}{R}$ yields $|\nabla h(z)| \le \frac{2}{\pi}\frac{R}{R^2 - r^2}\osc_{B(0,R)}(h)$ at $|z| = r < R$. At $R = \frac{15}{16}$ and $r = \frac{3}{4}$, $r\cdot\frac{2}{\pi}\frac{R}{R^2 - r^2} = \frac{40}{9\pi} < 1.415$, giving
\begin{align*}
  r|\nabla h(z)| &\le 1.415(2.15 + 0.065 s_0) < 3.06 + 0.092 s_0, \\
  r\partial_r W_{s_0}(z) &= s_0 + r\partial_r h(z) \ge 0.908 s_0 - 3.06 > 42.3
\end{align*}
(for $s_0 > 50$). Meanwhile, on $|z| = \frac{3}{4}$, $r\partial_r\Psi_\eta(z) \le \frac{9/16}{7/16} + \frac{(3/4)(3/4 + 1/3)}{(5/12)^2} < 6.0$. Thus $r\partial_r(W_{s_0} - \Psi_\eta) > 36$ on $|z| = \frac{3}{4}$, while $W_{s_0} - \Psi_\eta < 0$. Substituting the first-order radial expansion $(W_{s_0} - \Psi_\eta)(\lambda z) = (W_{s_0} - \Psi_\eta)(z) - \delta\, r\partial_r(W_{s_0} - \Psi_\eta)(z) + O(\delta^2)$ (valid on $|z| = \frac{3}{4}$, where $W_{s_0}$ and $\Psi_\eta$ are $C^\infty$) into $U_2 - U_1$ yields
\begin{align*}
  U_2(z) - U_1(z)
  &= \delta\!\left[\frac{W_{s_0}(z) - \Psi_\eta(z)}{s_0} - r\partial_r(W_{s_0} - \Psi_\eta)(z) - \log\!\left(\tfrac{3}{4}\right) + 1\right] + O(\delta^2) \\
  &\le -34\,\delta + O(\delta^2) < 0
\end{align*}
for all sufficiently small $\delta > 0$.
\item On $\D \setminus \lambda^{-1}\Omega_{s_0}^{\mathrm{ext}}$ (which lies in $\{|z| > \frac{15}{16}\}$ by Lemma~\ref{lem:nucleation}(1) and~(4)): $U_2(z) = \Psi_\eta(z) > \Psi_\eta(z) - \delta \ge W_{s_0}(z) + \delta\log|z| - \delta = U_1(z)$.
\end{enumerate}

Hence $U_\delta(z) := U_1(z)$ on $\{|z| \le \frac{3}{4}\}$ and $U_\delta(z) := \max(U_1(z), U_2(z))$ on $\{\frac{3}{4} < |z| < 1\}$ agrees with $U_1$ near $|z| = \frac{3}{4}$, so $U_\delta \in \SH(\D)$, $U_\delta \le \Psi_\eta$, $U_\delta(z) = (s_0 + \delta)\log|z| + O(1)$ near~$0$, and $U_\delta \equiv \Psi_\eta$ on $\D \setminus \lambda^{-1}\Omega_{s_0}^{\mathrm{ext}}$. By maximality of $W_{s_0 + \delta}$, $W_{s_0 + \delta} \ge U_\delta$, forcing $\Omega_{s_0 + \delta} \subseteq \lambda^{-1}\Omega_{s_0}^{\mathrm{ext}}$.

Finally, by domain monotonicity and dilation invariance ($G_{\lambda^{-1}D}(w_1, 0) = G_D(\lambda w_1, 0)$, since $\log|\lambda z| = \log|z| + \log\lambda$ preserves the unit pole at~$0$), we have
\begin{align*}
  G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)
  &\ge G_{\Omega_{s_0 + \delta}}(w_1, 0)
  \ge G_{\lambda^{-1}\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) \\
  &= G_{\Omega_{s_0}^{\mathrm{ext}}}\bigl((1-\delta)w_1, 0\bigr)
  = G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) - \delta\, r\partial_r G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) + O(\delta^2),
\end{align*}
which yields $0 \le \frac{G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0) - G_{\Omega_{s_0 + \delta}}(w_1, 0)}{\delta} \le 1 + |r\partial_r G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)| = M(w_1)$ for all sufficiently small $\delta > 0$.
\end{proof}

\begin{lemma}[Right difference dichotomy via Jensen--Besicovitch, Harnack, and bathtub]
\label{lem:dichotomy}
Fix $0 < \eta \le e^{-100}$ and any point $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$ (for example, $w_1 = -\frac{1}{3}$). Assume $g_{\Omega_\eta}(\cdot, 0) \in C^0(\Omega_\eta \setminus \{0\})$. Define $g(s) := G_{\Omega_s}(w_1, 0)$ for all parameters $s > 0$ with $w_1 \in \Omega_s$ (which includes an open neighborhood of $s_0$, with $g(s_0) = G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)$ by Lemma~\ref{lem:nucleation}(4)). Then at least one of the following holds:
\begin{enumerate}[label=\textup{Case~\arabic*:},leftmargin=4.6em]
\item $\lim_{\delta \to 0^+} \bigl(g(s_0 - \delta) - g(s_0)\bigr) = c_0 > 0$;
\item $\lim_{\delta \to 0^+} \bigl(g(s_0 - \delta) - g(s_0)\bigr) = 0$, and there exists a constant $c_*(w_1) > 0$ (independent of $\delta$) such that for all sufficiently small $\delta > 0$,
\[
  g(s_0 - \delta) - g(s_0) \;\ge\; \frac{c_*(w_1)}{\log(1/\delta)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Set $r_0 := \min\bigl(\frac{1}{24},\, \frac{1}{2}|w_1 - q_*|\bigr) > 0$. Since $I_{s_0} = \{q_*\}$ and $(s, z) \mapsto W_s(z)$ is jointly continuous (Lemma~\ref{lem:sandwich}(2)), for all sufficiently small $\delta \in (0, s_0 - 50)$ the compact island $I_{s_0 - \delta} := K_{s_0 - \delta} \cap B$ (separated from $K_{s_0 - \delta} \setminus B$ by $\Gamma \subset \Omega_{50} \subseteq \Omega_{s_0 - \delta}$ by Lemma~\ref{lem:nucleation}(1)) satisfies $I_{s_0 - \delta} \subset B(q_*, r_0) \Subset B$, and hence $w_1 \in \Omega_{s_0 - \delta}$. Since $\Omega_{s_0 - \delta} \subseteq \Omega_{s_0}$, $g(s_0 - \delta) - g(s_0) \ge 0$ is non-increasing as $\delta \searrow 0^+$, so its limit $c_0 \ge 0$ exists. If $c_0 > 0$, we are in Case~1. Assume therefore that $c_0 = 0$.

\emph{Step 1 (Uniform vanishing on $\Gamma$ by Harnack).} Consider $u_\delta(z) := G_{\Omega_{s_0 - \delta}}(z, 0) - G_{\Omega_{s_0}^{\mathrm{ext}}}(z, 0) \ge 0$ on the fixed connected open set $U_0 := B(0, \frac{15}{16}) \setminus \overline{B(q_*, r_0)}$, which contains both $w_1$ and $\Gamma$ and lies inside $\Omega_{s_0 - \delta}$ for all small $\delta > 0$. On $U_0$, the logarithmic poles at $0$ cancel identically, so $u_\delta \ge 0$ is harmonic on $U_0$ and satisfies $u_\delta(w_1) = g(s_0 - \delta) - g(s_0) \to 0$. By Harnack's inequality on a compact connected subset of $U_0$ containing $w_1$ and $\Gamma$, $\max_{z \in \Gamma} u_\delta(z) \to 0$ as $\delta \to 0^+$.

\emph{Step 2 (Non-negative superharmonic test function $H$ on $B(0, \frac{15}{16})$).} Define on $B(0, \frac{15}{16})$:
\[
  H(z) := -\delta\, G_{\Omega_{s_0}^{\mathrm{ext}}}(z, 0) - \bigl(W_{s_0 - \delta}(z) - W_{s_0}(z)\bigr).
\]
By Lemma~\ref{lem:sandwich}(3) (with $s_1 = s_0 - \delta < s_0 = s_2$, noting the lower bound~\eqref{eq:sandwich-lo} holds on all of $\Omega_{s_0}^{\mathrm{ext}} \supset B(0, \frac{15}{16})$), $H(z) \ge 0$ everywhere on $B(0, \frac{15}{16})$, and on $\Omega_{s_0 - \delta} \cap B(0, \frac{15}{16})$ we have
\[
  0 \;\le\; H(z) \;\le\; \delta\, u_\delta(z).
\]
In particular, $\max_{z \in \Gamma} H(z) \le \delta \max_{z \in \Gamma} u_\delta(z) = o(\delta)$, while at $z = q_* \in I_{s_0} \subseteq I_{s_0 - \delta}$ (where $W_{s_0 - \delta}(q_*) = \Psi_\eta(q_*) = W_{s_0}(q_*)$), we have $H(q_*) = h_0\,\delta$ with $h_0 := -G_{\Omega_{s_0}^{\mathrm{ext}}}(q_*, 0) > 0$. Moreover, in $\mathcal{D}'(B(0, \frac{15}{16}))$, $\frac{1}{2\pi}\Delta G_{\Omega_{s_0}^{\mathrm{ext}}}(\cdot, 0) = \delta_0$ and $\frac{1}{2\pi}\Delta W_{s_0} = s_0\,\delta_0$, so the poles at $0$ cancel identically and $H$ is non-negative superharmonic on all of $B(0, \frac{15}{16})$ with Riesz measure
\[
  \mu_\delta := -\frac{1}{2\pi}\Delta H = \frac{1}{2\pi}\Delta W_{s_0 - \delta} - (s_0 - \delta)\,\delta_0 \;\ge\; 0
\]
on $B(0, \frac{15}{16})$, which coincides with $\frac{1}{2\pi}\Delta W_{s_0 - \delta}$ on $B$ and is supported entirely on $I_{s_0 - \delta} \Subset B$.

\emph{Step 3 (Elementary Jensen--Besicovitch Riesz measure bound).} For every $x \in I_{s_0 - \delta}$ (where $W_{s_0 - \delta}(x) = \Psi_\eta(x)$) and every small $r > 0$, Jensen's formula gives
\begin{align*}
  (\log 2)\,\mu_\delta\bigl(B(x, r/2)\bigr)
  &\le \int_0^r \frac{\mu_\delta(B(x, t))}{t}\,dt
  = \frac{1}{2\pi}\int_0^{2\pi} W_{s_0 - \delta}(x + r e^{i\theta})\,d\theta - W_{s_0 - \delta}(x) \\
  &\le \frac{1}{2\pi}\int_0^{2\pi} \Psi_\eta(x + r e^{i\theta})\,d\theta - \Psi_\eta(x)
  = \frac{r^2}{4}\Delta\Psi_\eta(x) + o(r^2).
\end{align*}
Dividing by $\pi(r/2)^2 = \frac{\pi}{4} r^2$ yields $\limsup_{r \to 0^+} \frac{\mu_\delta(B(x, r))}{\pi r^2} \le M_1 := \frac{1}{\pi\log 2}\max_{\overline{B}}\Delta\Psi_\eta < \infty$ at every $x \in \supp(\mu_\delta)$. By Lebesgue--Besicovitch differentiation, $\mu_\delta$ is absolutely continuous with respect to planar Lebesgue measure $dA$, with $0 \le d\mu_\delta \le M_1\,\mathbf{1}_{I_{s_0 - \delta}}\,dA$ on $B$.

\emph{Step 4 (Riesz decomposition on $B$ and bathtub mass lower bound).} Applying the Riesz decomposition to $H$ on the smooth disc $B = B(\frac{1}{3}, \frac{1}{6})$ at $q_*$ (using $-G_B(q_*, \zeta) = \log\left|\frac{(1/6)^2 - \overline{(q_* - 1/3)}(\zeta - 1/3)}{(1/6)(q_* - \zeta)}\right| \le \log\frac{1/3}{|q_* - \zeta|}$) gives
\[
  h_0\,\delta = H(q_*) = H_B[H|_\Gamma](q_*) + \int_{I_{s_0 - \delta}} \bigl(-G_B(q_*, \zeta)\bigr)\,d\mu_\delta(\zeta)
  \le o(\delta) + \int_{I_{s_0 - \delta}} \log\frac{1/3}{|q_* - \zeta|}\,d\mu_\delta(\zeta),
\]
where $H_B[H|_\Gamma]$ denotes the Poisson integral of $H|_\Gamma$ on $B$. Set $m(\delta) := \mu_\delta(I_{s_0 - \delta})$. Note that $m(\delta) > 0$ for all sufficiently small $\delta > 0$ (otherwise $h_0\,\delta \le o(\delta)$, impossible), and $m(\delta) \le M_1 \Area(I_{s_0 - \delta}) \to 0$ as $\delta \to 0^+$ (since $I_{s_0 - \delta} \subset B(q_*, r)$ for every $r > 0$ once $\delta$ is small). By the bathtub rearrangement principle (maximizing $\int \log\frac{1/3}{|q_* - \zeta|}\,d\mu$ subject to $0 \le d\mu \le M_1\,dA$ and $\int d\mu = m(\delta)$ by concentrating density $M_1$ on $B(q_*, \rho)$ where $\pi M_1 \rho^2 = m(\delta)$):
\[
  h_0\,\delta - o(\delta) \le M_1 \int_0^\rho 2\pi r \log\frac{1}{3r}\,dr = \Phi\bigl(m(\delta)\bigr),
  \qquad
  \Phi(m) := m\left(\frac{1}{2}\log\frac{\pi M_1}{9m} + \frac{1}{2}\right).
\]
Substituting $m_0(\delta) := \frac{h_0\,\delta}{\log(1/\delta)}$ yields $\Phi(m_0(\delta)) = \bigl(\frac{h_0}{2} + o(1)\bigr)\delta < h_0\,\delta - o(\delta) \le \Phi(m(\delta))$ for all sufficiently small $\delta > 0$. Since $\Phi$ is strictly increasing on $(0, \frac{\pi M_1}{9})$ and $m(\delta), m_0(\delta) \to 0$, this forces $m(\delta) \ge \frac{h_0\,\delta}{\log(1/\delta)}$ for all sufficiently small $\delta > 0$.

\emph{Step 5 (Riesz decomposition on $B(0, \frac{15}{16})$).} Since $H \ge 0$ is non-negative superharmonic on the fixed disc $B(0, \frac{15}{16})$, its boundary harmonic component $H_{B(0, 15/16)}[H|_{\partial B(0, 15/16)}]$ is non-negative automatically. Thus at $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$:
\[
  \delta\bigl(g(s_0 - \delta) - g(s_0)\bigr) \ge H(w_1) \ge \int_{I_{s_0 - \delta}} \bigl(-G_{B(0, 15/16)}(w_1, \zeta)\bigr)\,d\mu_\delta(\zeta)
  \ge c_1(w_1)\, m(\delta) \ge \frac{c_1(w_1) h_0\,\delta}{\log(1/\delta)},
\]
where $c_1(w_1) := \min_{\zeta \in \overline{B(q_*, r_0)}} (-G_{B(0, 15/16)}(w_1, \zeta)) > 0$. Dividing by $\delta$ gives Case~2 with $c_*(w_1) := c_1(w_1) h_0 > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The geometric assertions follow from Proposition~\ref{prop:geom}. By B\l ocki~\cite{Blocki2000} (or directly under the contradiction hypothesis $g_{\Omega_\eta}(\cdot, 0) \in C^2(\Omega_\eta \setminus \{0\})$), $g_{\Omega_\eta}(\cdot, 0) \in C^1(\Omega_\eta \setminus \{0\}) \subset C^0(\Omega_\eta \setminus \{0\})$, so $u(w_1, \cdot)$ is $C^1$ on $(-\infty, -\Psi_\eta(w_1))$ and all hypotheses of Lemmas~\ref{lem:sandwich}--\ref{lem:dichotomy} hold. Fix any $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$, and write $g(s) := G_{\Omega_s}(w_1, 0)$ for all $s > 0$ with $w_1 \in \Omega_s$ (which includes an open neighborhood of $s_0$, with $g(s_0) = G_{\Omega_{s_0}^{\mathrm{ext}}}(w_1, 0)$). We establish the one-sided difference-quotient bounds on $\partial_t u(w_1, \cdot)$ directly from global $C^1$ regularity.

\emph{Step 1 (Strict interiority).} Define $F_c(z) := (1 + s_0) G_{\Omega_{s_0}^{\mathrm{ext}}}(z, 0) + \Psi_\eta(z) - W_{s_0}(z)$ on $\Omega_{s_0}^{\mathrm{ext}} \setminus \{0\}$. On $\Omega_{s_0}^{\mathrm{ext}} \setminus \{0\}$, $\Delta F_c = \Delta\Psi_\eta > 0$ (strictly subharmonic); near $0$, $F_c(z) = (1 + s_0 - s_0)\log|z| + O(1) = \log|z| + O(1) \to -\infty$; and at every regular boundary point of $\partial\Omega_{s_0}^{\mathrm{ext}}$ (outside a polar set), $F_c \to 0$. By the Extended Strong Maximum Principle, $F_c(w_1) < 0$, i.e., $t_c(w_1) < -\Psi_\eta(w_1)$, so $(w_1, e^{t_c(w_1)}\mathbf{e}) \in \Omega_\eta \setminus \{0\}$ is strictly interior.

\emph{Step 2 (Exact subdifferential identification).} For every $s > 0$ with $w_1 \in \Omega_s$, Lemma~\ref{lem:sandwich}(3) gives $\partial_s^+ W_s(w_1) \le g(s) \le \partial_s^- W_s(w_1)$. Since $v_\alpha(w_1) = \alpha W_{(1-\alpha)/\alpha}(w_1)$ is concave in $\alpha = \frac{1}{1+s}$ with one-sided derivatives $\partial_\alpha^\pm v_\alpha(w_1) = W_s(w_1) - (1+s)\partial_s^\mp W_s(w_1)$, defining
\[
  t(s) := (1 + s)\, g(s) - W_s(w_1)
\]
gives $-\partial_\alpha^- v_\alpha(w_1) \le t(s) \le -\partial_\alpha^+ v_\alpha(w_1)$ for every $s > 0$ with $w_1 \in \Omega_s$, i.e., $t(s) \in \partial(-v_\bullet(w_1))(\frac{1}{1+s})$. Note $t(s_0) = t_c(w_1)$, and by the exact same maximum principle as in Step~1, $t(s) < -\Psi_\eta(w_1)$ whenever $w_1 \in \Omega_s$. By Fenchel--Young duality and global $C^1$ regularity of $u(w_1, \cdot)$ on $(-\infty, -\Psi_\eta(w_1))$, we obtain
\begin{equation}
\label{eq:fy-main}
  \partial_t u\bigl(w_1, t(s)\bigr) = \frac{1}{1 + s} \qquad \text{for every } s > 0 \text{ with } w_1 \in \Omega_s.
\end{equation}

\emph{Step 3 (Strictly positive lower bound from left difference quotients of $\partial_t u$).} For small $\delta > 0$, set $\Delta t_- := t(s_0) - t(s_0 + \delta)$. Using the upper bound $W_{s_0 + \delta}(w_1) - W_{s_0}(w_1) \le \delta\, g(s_0)$ from~\eqref{eq:sandwich-hi} and Lemma~\ref{lem:dilation}:
\begin{align*}
  \Delta t_- &= (1 + s_0)g(s_0) - (1 + s_0 + \delta)g(s_0 + \delta) + \bigl(W_{s_0 + \delta}(w_1) - W_{s_0}(w_1)\bigr) \\
  &\le (1 + s_0 + \delta)\bigl(g(s_0) - g(s_0 + \delta)\bigr) \le (1 + s_0 + \delta) M(w_1)\,\delta.
\end{align*}
Meanwhile $\Delta t_- \ge 0$ (since $s \mapsto t(s)$ is non-increasing by convexity of $u$), and $\Delta t_- > 0$ strictly because $t(s_0 + \delta) = t(s_0)$ would force $\frac{1}{1+s_0+\delta} = \partial_t u(w_1, t(s_0+\delta)) = \partial_t u(w_1, t(s_0)) = \frac{1}{1+s_0}$, impossible. Moreover $\Delta t_- \to 0^+$ as $\delta \to 0^+$. Dividing $\Delta\alpha_- := \frac{1}{1+s_0} - \frac{1}{1+s_0+\delta} = \frac{\delta}{(1+s_0)(1+s_0+\delta)}$ by $\Delta t_-$ and using~\eqref{eq:fy-main} yields
\begin{equation}
\label{eq:left-lb}
\begin{aligned}
  \liminf_{\delta \to 0^+} \frac{\partial_t u(w_1, t_c) - \partial_t u(w_1, t(s_0 + \delta))}{t_c - t(s_0 + \delta)}
  &= \liminf_{\delta \to 0^+} \frac{\Delta\alpha_-}{\Delta t_-} \\
  &\ge \frac{1}{(1 + s_0)^3 M(w_1)} > 0.
\end{aligned}
\end{equation}

\emph{Step 4 (Vanishing limit of right difference quotients of $\partial_t u$ via Lemma~\ref{lem:dichotomy}).} For small $\delta > 0$, set $\Delta t_+ := t(s_0 - \delta) - t(s_0) \ge 0$. Applying the lower bound~\eqref{eq:sandwich-lo} with $s_1 = s_0 - \delta < s_0 = s_2$ gives $W_{s_0}(w_1) - W_{s_0 - \delta}(w_1) \ge \delta\, g(s_0)$, i.e., $W_{s_0 - \delta}(w_1) - W_{s_0}(w_1) \le -\delta\, g(s_0)$, and hence
\[
  \Delta t_+ = (1 + s_0 - \delta)g(s_0 - \delta) - (1 + s_0)g(s_0) - \bigl(W_{s_0 - \delta}(w_1) - W_{s_0}(w_1)\bigr)
  \ge (1 + s_0 - \delta)\bigl(g(s_0 - \delta) - g(s_0)\bigr).
\]
\begin{itemize}[leftmargin=1.5em]
\item In Case~1 of Lemma~\ref{lem:dichotomy} ($g(s_0 - \delta) - g(s_0) \to c_0 > 0$), we have $t(s_0 - \delta) \ge t_c(w_1) + \frac{1+s_0}{2} c_0$ for all small $\delta > 0$, while $\partial_t u(w_1, t(s_0 - \delta)) = \frac{1}{1+s_0-\delta} \to \frac{1}{1+s_0} = \partial_t u(w_1, t_c(w_1))$. By monotonicity of $\partial_t u(w_1, \cdot)$, $\partial_t u(w_1, t) \equiv \frac{1}{1+s_0}$ on $[t_c(w_1),\, t_c(w_1) + \frac{1+s_0}{2} c_0]$, so the right derivative of $\partial_t u(w_1, \cdot)$ at $t_c(w_1)$ equals~$0$.
\item In Case~2 of Lemma~\ref{lem:dichotomy} ($g(s_0 - \delta) - g(s_0) \to 0$ with $g(s_0 - \delta) - g(s_0) \ge \frac{c_*(w_1)}{\log(1/\delta)}$), we have $t(s_0 - \delta) \to t_c(w_1)^+$ (since $W_{s_0-\delta}(w_1) \to W_{s_0}(w_1)$ and $g(s_0-\delta) \to g(s_0)$) and $\Delta t_+ \ge \frac{(1 + s_0 - \delta) c_*(w_1)}{\log(1/\delta)} > 0$. Dividing $\Delta\alpha_+ := \frac{1}{1+s_0-\delta} - \frac{1}{1+s_0} = \frac{\delta}{(1+s_0)(1+s_0-\delta)}$ by $\Delta t_+$ gives
\begin{align*}
  0 \;\le\; \lim_{\delta \to 0^+} \frac{\partial_t u(w_1, t(s_0 - \delta)) - \partial_t u(w_1, t_c)}{t(s_0 - \delta) - t_c}
  &= \lim_{\delta \to 0^+} \frac{\Delta\alpha_+}{\Delta t_+} \\
  &\le \lim_{\delta \to 0^+} \frac{\delta\,\log(1/\delta)}{(1+s_0)(1+s_0-\delta)^2 c_*(w_1)} = 0.
\end{align*}
\end{itemize}
In either case, the right difference quotients of $\partial_t u(w_1, \cdot)$ at $t_c(w_1)$ tend to~$0$, which is incompatible with the strictly positive left lower bound~\eqref{eq:left-lb}. Therefore $t \mapsto u(w_1, t)$ is not twice differentiable at $t = t_c(w_1)$ for any $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$, and in particular $g_{\Omega_\eta}(\cdot, 0) \notin C^2(\Omega_\eta \setminus \{0\})$.
\end{proof}

\FloatBarrier
\section{Explicit annular model and proof of \texorpdfstring{Theorem~\ref{thm:annular}}{Theorem 1.2}}
\label{sec:annular}

We now turn to the annular domain $\Omega_{\mathrm{exp}} \subset \C^2$ defined in~\eqref{eq:omega-exp}. Figure~\ref{fig:neckpinch} illustrates both the Hele--Shaw neck-pinch in the universal covering strip $\widetilde{A} = (-7, 7) \times \R$ and the resulting strict quantitative gap between the explicit right curvature limit $\frac{8\pi^2}{(\pi^2+2)^3}$ and our proved upper bound on left difference quotients of $\partial_t u$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[x=1cm, y=1cm, font=\footnotesize]

\node[anchor=west, font=\small\bfseries] at (-2.55, 4.46) {(a) Neck-pinch in strip $\widetilde{A}$ \& conformal map $Z$};

\begin{scope}[shift={(-0.10, 0.15)}, scale=0.35]
  \fill[gray!8] (-7, -10.2) rectangle (7, 10.2);
  \draw[black, line width=0.85pt] (-7, -10.2) -- (-7, 10.2) (7, -10.2) -- (7, 10.2);
  \node[font=\scriptsize, anchor=north] at (-7, -10.4) {$\rho = -7$};
  \node[font=\scriptsize, anchor=north] at (7, -10.4) {$\rho = 7$};

  \def\Rvis{3.401}
  \def\PIv{3.1416}
  \def\TWOPI{6.2832}
  \def\Wvis{1.304}

  \fill[blue!10] (0, -\TWOPI) circle (\Rvis);
  \fill[red!14] (0, 0) circle (\Rvis);
  \fill[red!14] (0, \TWOPI) circle (\Rvis);
  \begin{scope}
    \clip (0, 0) circle (\Rvis);
    \fill[pattern=north east lines, pattern color=red!65] (0, \TWOPI) circle (\Rvis);
    \fill[pattern=north east lines, pattern color=blue!55] (0, -\TWOPI) circle (\Rvis);
  \end{scope}

  \draw[red!78!black, line width=1.1pt] (0, \TWOPI) circle (\Rvis);
  \draw[red!78!black, line width=1.1pt] (0, 0) circle (\Rvis);
  \draw[blue!65!black, line width=0.95pt] (0, -\TWOPI) circle (\Rvis);

  \draw[teal!70!black, densely dashed, line width=0.85pt] (0, 0) circle (\PIv);
  \draw[teal!70!black, densely dashed, line width=0.85pt] (0, \TWOPI) circle (\PIv);
  \draw[teal!70!black, densely dashed, line width=0.85pt] (0, -\TWOPI) circle (\PIv);

  \fill[black] (0, 0) circle (0.18) (0, \TWOPI) circle (0.18) (0, -\TWOPI) circle (0.18);
  \node[font=\scriptsize\bfseries, anchor=west] at (0.28, 0.0) {$0$};
  \node[font=\scriptsize\bfseries, anchor=west] at (0.28, \TWOPI) {$2\pi i$};
  \node[font=\scriptsize\bfseries, anchor=west] at (0.28, -\TWOPI) {$-2\pi i$};

  \fill[red!85!black] (-\Wvis, \PIv) circle (0.17) (\Wvis, \PIv) circle (0.17);
  \draw[red!85!black, line width=0.95pt] (-\Wvis, \PIv) -- (\Wvis, \PIv);

  \fill[blue!80!black] (0, 2.2) circle (0.17);
  \node[font=\scriptsize\bfseries, text=blue!80!black, anchor=east] at (-0.28, 1.95) {$z$};

  \node[font=\scriptsize\bfseries, text=red!80!black, anchor=west] at (3.75, 7.8) {$U_\delta^+$};
  \draw[-{Stealth[length=4pt]}, red!80!black, line width=0.65pt] (3.75, 7.6) -- (2.95, 6.9);

  \node[font=\scriptsize\bfseries, text=red!85!black, anchor=west, align=left] at (3.45, 3.3) {neck\\[-1pt]$\pm w{+}i\pi$};
  \draw[-{Stealth[length=4pt]}, red!85!black, line width=0.65pt] (3.45, 3.20) -- (1.50, 3.16);

  \node[font=\scriptsize, text=teal!70!black, anchor=east, align=right] at (-3.55, -0.5) {$B(0,\pi)$\\[-1pt]\tiny($\lambda{=}\lambda_c$)};
  \draw[-{Stealth[length=4pt]}, teal!70!black, line width=0.65pt] (-3.55, -0.4) -- (-3.15, -0.2);

  \node[font=\scriptsize, text=blue!65!black, anchor=west, align=left] at (2.35, -9.20) {$B(-2\pi i,$\\[-1pt]$R_\delta)$};
  \draw[-{Stealth[length=4pt]}, blue!65!black, line width=0.6pt] (2.30, -8.95) -- (1.92, -8.72);
\end{scope}

\begin{scope}[shift={(5.10, 1.65)}]
  \draw[-{Stealth[length=5pt]}, red!78!black, line width=1.05pt]
    (-2.22, 0.35) to[bend left=18]
    node[above, font=\scriptsize, xshift=1pt, yshift=1pt] {$Z(\zeta) = \left(\frac{w+\zeta}{w-\zeta}\right)^\beta$}
    (-0.14, 0.35);
  \fill[red!10] (0.08, -1.20) rectangle (2.60, 1.25);
  \draw[black, line width=0.9pt] (0.08, -1.30) -- (0.08, 1.32);
  \draw[-{Stealth[length=3.5pt]}, gray!65!black, line width=0.55pt] (-0.08, 0.02) -- (2.56, 0.02);
  \node[font=\scriptsize\bfseries, anchor=south west] at (0.18, 0.88) {$\{\operatorname{Re} Z > 0\}$};
  \fill[black] (0.24, 0.65) circle (1.6pt);
  \node[font=\tiny, anchor=west] at (0.30, 0.65) {$Z(i\pi) \approx i$};
  \fill[blue!80!black] (0.30, -0.65) circle (1.6pt);
  \node[font=\tiny, text=blue!80!black, anchor=west] at (0.36, -0.65) {$Z(z{-}i\pi) \approx -i$};
\end{scope}

\begin{scope}[shift={(16.55, -2.75)}, xscale=4.10, yscale=62.5]
  \node[anchor=south, font=\small\bfseries] at (-0.90, 0.109) {(b) Curvature $\partial_{tt}u(0, 2.5, t)$ vs.\ left ceiling};
  \foreach \y in {0.02, 0.04, 0.06, 0.08} {
    \draw[gray!24, very thin] (-1.85, \y) -- (0.05, \y);
  }

  \fill[red!12] (-1.85, 0.0) rectangle (-1.1333, 0.01463);
  \fill[pattern=north east lines, pattern color=red!45] (-1.85, 0.01463) rectangle (-1.1333, 0.04722);

  \draw[red!80!black, densely dashed, line width=1.2pt] (-1.85, 0.01463) -- (-1.1333, 0.01463);

  \draw[blue!70!black, dotted, line width=0.95pt] (-1.85, 0.04722) -- (-1.1333, 0.04722);

  \draw[black, densely dashed, line width=0.9pt] (-1.1333, 0.0) -- (-1.1333, 0.098);
  \draw[gray!65!black, line width=0.8pt] (0.0, 0.0) -- (0.0, 0.098);

  \draw[blue!75!black, line width=1.6pt] plot coordinates {\figThreeBCurve};

  \fill[blue!75!black] (-1.1333, 0.04722) circle (0.021 and 0.0014);
  \fill[red!80!black] (-1.1333, 0.01463) circle (0.021 and 0.0014);

  \draw[{Stealth[length=4pt]}-{Stealth[length=4pt]}, red!82!black, line width=1.0pt]
    (-1.25, 0.0156) -- (-1.25, 0.0462);
  \node[fill=white, text=red!82!black, font=\scriptsize\bfseries, inner sep=1.5pt, anchor=east]
    at (-1.29, 0.031) {strict gap};

  \draw[black, line width=0.8pt] (-1.85, 0.0) rectangle (0.05, 0.098);
  \foreach \x/\lbl in {-1.6/{$-1.6$}, -1.1333/{$t_c$}, -0.6/{$-0.6$}, 0/{$0$}} {
    \draw (\x, 0.0) -- (\x, -0.0022);
    \node[font=\scriptsize, anchor=north] at (\x, -0.0028) {\lbl};
  }
  \foreach \y/\lbl in {0/{$0$}, 0.02/{$0.02$}, 0.04/{$0.04$}, 0.06/{$0.06$}, 0.08/{$0.08$}} {
    \draw (-1.85, \y) -- (-1.88, \y);
    \node[font=\scriptsize, anchor=east] at (-1.89, \y) {\lbl};
  }
  \node[font=\scriptsize, anchor=north] at (-0.90, -0.010) {$t = \log|w_2|$};

  \node[font=\scriptsize\bfseries, text=blue!75!black, align=left, anchor=west] at (-1.05, 0.082)
    {Explicit formula\\[-1pt]on $(t_c, 0)$};
  \node[font=\scriptsize, text=blue!75!black, align=left, anchor=west, fill=white, inner sep=1.2pt] at (-1.05, 0.041)
    {$\lim_{t\to t_c^+}\!\partial_{tt}u = \frac{8\pi^2}{(\pi^2+2)^3}$\\[-0.5pt]$\hphantom{\lim_{t\to t_c^+}\!\partial_{tt}u} \approx 0.0472$};
  \node[font=\scriptsize, text=red!80!black, align=left, anchor=west, fill=white, inner sep=1.2pt] at (-1.05, 0.0155)
    {Left $\limsup \le \frac{8\pi^2}{(\pi^2+2)^3}\frac{1}{1+\pi^2\kappa}$\\[-0.5pt]$\hphantom{\text{Left }\limsup} \approx 0.0146$};
  \draw[-{Stealth[length=3.5pt]}, red!80!black, line width=0.6pt] (-1.06, 0.0146) -- (-1.11, 0.0146);
  \node[font=\scriptsize, text=gray!45!black, anchor=south] at (-1.1333, 0.0985) {$\Sigma_c$};
  \node[font=\scriptsize, text=gray!45!black, anchor=south] at (0.0, 0.0985) {$\partial\Omega_{\mathrm{exp}}$};
\end{scope}

\end{tikzpicture}%
}
\caption{Hele--Shaw topological neck-pinch in the annular model $\Omega_{\mathrm{exp}}$ (Theorem~\ref{thm:annular}). (a)~In the covering strip $\widetilde{A} = (-7, 7) \times \R$, the radial discs $B(2\pi i k, \sqrt{2\lambda})$ touch tangentially at $\pm i\pi$ when $\lambda = \lambda_c = \frac{\pi^2}{2}$ (dashed teal) and overlap across necks $[-w, w] \pm i\pi$ for $\lambda = \lambda_c + \delta$; the exact M\"obius-sector map $Z(\zeta)$ sends $U_\delta^+ = B(0, R_\delta) \cup B(2\pi i, R_\delta)$ conformally onto $\{\Re Z > 0\}$. (b)~At $z = 2.5i$ ($\rho = 0, \theta = 2.5$), the explicit curvature $\partial_{tt}u$ on $(t_c, 0)$ (solid blue) approaches $\frac{8\pi^2}{(\pi^2+2)^3} \approx 0.0472$ as $t \to t_c^+$, separated by a strict hatched gap from the proved upper ceiling $\approx 0.0146$ on left difference quotients of $\partial_t u$.}
\label{fig:neckpinch}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:annular}]
We divide the proof into four steps.

\emph{Step 1 (Smoothness and strict pseudoconvexity).} On $\{r \le 0\}$, $\chi(\rho) \le 1$ forces $|\rho| \le 7$, so $\overline{\Omega_{\mathrm{exp}}} \Subset \C^* \times \C$ is compact. On $\partial\Omega_{\mathrm{exp}} = \{r = 0\}$: if $w_2 \neq 0$, then $\partial_{w_2} r = \bar{w}_2 e^{\rho^2} \neq 0$; if $w_2 = 0$, then $|\rho| = 7$ where $\chi'(\pm 7) \neq 0$, so $\partial_{w_1} r \neq 0$. Computing the complex Hessian directly in $(w_1, w_2)$ ($\partial_{w_1} = \frac{1}{2w_1}\partial_\rho$) gives
\[
  r_{w_1\bar{w}_1} = \frac{|w_2|^2(2 + 4\rho^2)e^{\rho^2} + \chi''(\rho)}{4|w_1|^2},
  \qquad
  r_{w_1\bar{w}_2} = \frac{\rho w_2 e^{\rho^2}}{w_1},
  \qquad
  r_{w_2\bar{w}_2} = e^{\rho^2},
\]
so the $4\rho^2$ terms cancel identically and $\det H_{\C}(r) = \frac{e^{\rho^2}}{4|w_1|^2}(2|w_2|^2 e^{\rho^2} + \chi''(\rho)) \ge 0$ everywhere on $\C^* \times \C$ (with $r_{w_2\bar{w}_2} = e^{\rho^2} > 0$), and $\det H_{\C}(r) > 0$ strictly at every point of $\partial\Omega_{\mathrm{exp}}$ (for $w_2 \neq 0$ the first term is positive; for $w_2 = 0$, $|\rho| = 7 > 4$ so $\chi''(\pm 7) > 0$). Thus $r$ is plurisubharmonic on $\overline{\Omega_{\mathrm{exp}}}$ and strictly plurisubharmonic in a neighborhood of $\partial\Omega_{\mathrm{exp}}$, so $\Omega_{\mathrm{exp}}$ is smoothly bounded and strictly pseudoconvex.

\emph{Step 2 (Kiselman--Legendre duality, collar containment $\overline{\Omega_\lambda} \Subset A$, and universal-cover envelope).} Let $A := \{e^{-7} < |w_1| < e^7\}$ be the base annulus, $\Phi(\rho) := (1 - \chi(\rho)) e^{-\rho^2}$, and $\phi(\rho) := -\frac{1}{2}\log\Phi(\rho) = \frac{1}{2}\rho^2 - \frac{1}{2}\log(1 - \chi(\rho))$ (note $\phi(\rho) \equiv \frac{1}{2}\rho^2$ on $|\rho| \le 4$, and $\phi''(\rho) = 1 + \frac{\chi''(1-\chi) + (\chi')^2}{2(1-\chi)^2} \ge 1 > 0$ on $(-7, 7)$). Since $r \in \PSH(\C^* \times \C)$, the same glued global barrier as in Lemma~\ref{lem:duality}(2) yields a constant $C > 0$ such that $C\, r(w_1, w_2) \le g_{\Omega_{\mathrm{exp}}}((w_1, w_2), (1, 0)) \le 0$ on $\Omega_{\mathrm{exp}} \setminus B_{\C^2}((1, 0), \frac{1}{4})$ (in particular on $\{|\rho| \ge 1\} \cap \Omega_{\mathrm{exp}}$). Moreover, both $G_A(w_1, 1)$ (the 2D Dirichlet Green function of $A$ with pole at $w_1 = 1$) and $t + \phi(\log|w_1|)$ are negative plurisubharmonic competitors on $\Omega_{\mathrm{exp}}$ with logarithmic pole at $(1, 0)$, giving $\max(G_A(w_1, 1),\, t + \phi(\log|w_1|)) \le u(\rho, \theta, t) \le 0$. Applying the same Kiselman--Legendre duality as in Lemma~\ref{lem:duality} (via the pseudoconvex tube $\{(w_1, \xi) \in A \times \C : \Re\xi + \phi(\log|w_1|) < 0\}$), we obtain $u(\rho, \theta, t) = \sup_{\alpha \in [0, 1]}(v_\alpha(e^{\rho+i\theta}) + \alpha t)$, where $v_0(w_1) = G_A(w_1, 1)$, $v_1(w_1) = \phi(\log|w_1|)$, and for $\alpha \in (0, 1)$ ($\lambda := \frac{1-\alpha}{\alpha} > 0$), $v_\alpha(w_1) = \alpha W_\lambda(w_1)$ is the 2D obstacle envelope on $A$ with obstacle $\phi(\log|w_1|)$ and pole $\lambda\log|w_1 - 1| + O(1)$ at $w_1 = 1$.

Furthermore, $\overline{\Omega_\lambda} \Subset A$ holds for every $\lambda > 0$ (where $\Omega_\lambda := \{w_1 \in A : W_\lambda(w_1) < \phi(\log|w_1|)\}$): for any $|\rho| \in [1, 7)$ and $s := t + \phi(\rho) < 0$, we have $e^{2t}e^{\rho^2} = (1 - \chi(\rho)) e^{2s}$ and hence $r(w_1, e^t) = (1 - \chi(\rho))(e^{2s} - 1) \ge 2(1 - \chi(\rho)) s$; therefore
\[
  u(\rho, \theta, t) - \alpha t \;\ge\; C\, r(w_1, e^t) - \alpha(s - \phi(\rho))
  \;\ge\; \bigl(2C(1 - \chi(\rho)) - \alpha\bigr) s + \alpha\phi(\rho) \;\ge\; \alpha\phi(\rho)
\]
whenever $2C(1 - \chi(\rho)) \le \alpha$ (which holds on collars near $|\rho| = 7$ since $\chi(\pm 7) = 1$). Taking $\inf_{t < -\phi(\rho)}$ forces $W_\lambda(w_1) = \phi(\rho)$ near $|\rho| = 7$, so $\overline{\Omega_\lambda} \Subset A$. Under $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \in C^0(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$, the lower bound $u \ge G_A(w_1, 1)$ provides uniform $t \to -\infty$ coercivity for Berge's maximum theorem on compact subsets of $A \setminus \{1\}$, so joint continuity of $(\lambda, w_1) \mapsto W_\lambda(w_1)$, connectedness of $\Omega_\lambda$, and the exact sandwich inequality of Lemma~\ref{lem:sandwich}(3) (replacing the lower pole barrier $h_s$ in the proof of Lemma~\ref{lem:sandwich}(3) by $\lambda G_A(w_1, 1) \le W_\lambda(w_1)$, which matches the $\lambda\log|w_1 - 1|$ singularity at $w_1 = 1$ since $\lambda G_A(\cdot, 1) \le 0 \le \phi(\log|\cdot|)$ is admissible for $W_\lambda$) hold verbatim on $A$.

Lift via the holomorphic covering $\pi_{\mathrm{cov}}(\rho + i\theta) = e^{\rho + i\theta}$ to the infinite strip $\widetilde{A} := (-7, 7) \times \R$, and let $\widetilde{W}_\lambda(z)$ ($z = \rho + i\theta$) be the obstacle envelope on $\widetilde{A}$ with obstacle $\phi(\rho)$ and single pole $\lambda\log|z| + O(1)$ at $z = 0$ (since $\log|e^z - 1| = \log|z| + O(|z|)$ near $0$). For every $\lambda \in (0, 8]$, $\sqrt{2\lambda} \le 4$, so $B(0, \sqrt{2\lambda}) \subset \{|\rho| \le 4\}$ where $\phi(\rho) \equiv \frac{1}{2}\rho^2 = \frac{1}{4}(\rho^2 + \theta^2) + \frac{1}{4}(\rho^2 - \theta^2)$. Define
\[
  \widetilde{W}_\lambda^{\mathrm{ex}}(\rho, \theta) :=
  \begin{cases}
    \frac{1}{4}(\rho^2 - \theta^2) + \frac{\lambda}{2}\left(1 + \log\frac{\rho^2+\theta^2}{2\lambda}\right), & \rho^2 + \theta^2 < 2\lambda, \\
    \phi(\rho), & \rho^2 + \theta^2 \ge 2\lambda.
  \end{cases}
\]
Direct differentiation shows $\widetilde{W}_\lambda^{\mathrm{ex}}$ matches $\phi(\rho) = \frac{1}{2}\rho^2$ to order $C^1$ across $\partial B(0, \sqrt{2\lambda})$, is harmonic on $B(0, \sqrt{2\lambda}) \setminus \{0\}$ with pole $\lambda\log|z| + O(1)$ at $0$, and satisfies $\phi(\rho) - \widetilde{W}_\lambda^{\mathrm{ex}}(\rho, \theta) = \frac{\lambda}{2}(s - 1 - \log s) > 0$ for $s = \frac{\rho^2+\theta^2}{2\lambda} \in (0, 1)$. Thus $\widetilde{W}_\lambda^{\mathrm{ex}} \in \SH(\widetilde{A})$ is admissible, and by the maximum principle on $B(0, \sqrt{2\lambda})$ every admissible $W \le \phi$ satisfies $W \le \widetilde{W}_\lambda^{\mathrm{ex}}$. Therefore $\widetilde{W}_\lambda \equiv \widetilde{W}_\lambda^{\mathrm{ex}}$ and $\widetilde{\Omega}_\lambda \equiv B(0, \sqrt{2\lambda})$ for all $\lambda \in (0, 8]$.

\emph{Step 3 (Exact closed form for $\lambda \le \lambda_c := \frac{\pi^2}{2}$ and fusion inclusion for $\lambda > \lambda_c$).}
For every $\lambda > 0$, the pullback $W_\lambda \circ \pi_{\mathrm{cov}}$ is subharmonic on $\widetilde{A}$, $\le \phi$, and has pole $\lambda\log|z| + O(1)$ at $0$, so $W_\lambda \circ \pi_{\mathrm{cov}} \le \widetilde{W}_\lambda$ everywhere on $\widetilde{A}$, giving the inclusion $\Omega_\lambda \supseteq \pi_{\mathrm{cov}}(\widetilde{\Omega}_\lambda)$ for all $\lambda > 0$.

For every $\lambda \in (0, \frac{\pi^2}{2}]$, the translated open discs $B(2\pi i k, \sqrt{2\lambda})$ ($k \in \Z$) are pairwise disjoint inside $\widetilde{A}$ (with tangency only at $\lambda = \frac{\pi^2}{2}$). Define the $2\pi i$-periodic function $\widetilde{W}_\lambda^{\mathrm{per}}$ on $\widetilde{A}$ by $\widetilde{W}_\lambda^{\mathrm{per}}(z) := \widetilde{W}_\lambda^{\mathrm{ex}}(z - 2\pi i k)$ on $B(2\pi i k, \sqrt{2\lambda})$ ($k \in \Z$) and $\widetilde{W}_\lambda^{\mathrm{per}}(z) := \phi(\Re z)$ on the complement. For $\lambda \in (0, \frac{\pi^2}{2})$, the closed discs $\overline{B(2\pi i k, \sqrt{2\lambda})}$ are disjoint and $\widetilde{W}_\lambda^{\mathrm{ex}}$ matches $\phi$ to order $C^1$ on each boundary circle, so $\widetilde{W}_\lambda^{\mathrm{per}} \in \SH(\widetilde{A})$; at $\lambda = \frac{\pi^2}{2}$, $\widetilde{W}_{\pi^2/2}^{\mathrm{per}} = \lim_{\mu \nearrow \pi^2/2} \widetilde{W}_\mu^{\mathrm{per}}$ is a decreasing limit of subharmonic functions (and remains $C^1$ across every boundary circle including tangencies), hence $\widetilde{W}_{\pi^2/2}^{\mathrm{per}} \in \SH(\widetilde{A})$. Because $\widetilde{W}_\lambda^{\mathrm{per}}$ is $2\pi i$-periodic, $\le \phi$, and has pole $\lambda\log|z - 2\pi i k| + O(1)$ at each $2\pi i k$, it descends to an admissible function $w_\lambda \in \SH(A)$ with $w_\lambda \circ \pi_{\mathrm{cov}} = \widetilde{W}_\lambda^{\mathrm{per}}$, yielding $W_\lambda \ge w_\lambda$ on $A$. On the central fundamental strip $\{|\theta| \le \pi\}$ (where $\widetilde{W}_\lambda^{\mathrm{per}} \equiv \widetilde{W}_\lambda$), combining with $W_\lambda \circ \pi_{\mathrm{cov}} \le \widetilde{W}_\lambda$ gives $W_\lambda \circ \pi_{\mathrm{cov}} \equiv \widetilde{W}_\lambda$ identically on $(-7, 7) \times [-\pi, \pi]$, and hence $\Omega_\lambda \equiv \pi_{\mathrm{cov}}(B(0, \sqrt{2\lambda}))$ for all $\lambda \in (0, \frac{\pi^2}{2}]$.

Fix $z = \rho + i\theta \in B(0, \pi) \setminus \{0\}$. For $0 < \lambda \le \frac{|z|^2}{2}$, $z$ lies in the coincidence set ($W_\lambda(\pi_{\mathrm{cov}}(z)) = \phi(\rho) = \frac{\rho^2}{2}$). On the explicitly computed non-coincidence branch $\frac{|z|^2}{2} < \lambda \le \frac{\pi^2}{2}$ (equivalently $\alpha = \frac{1}{1+\lambda} \in [\alpha_c,\, \frac{2}{2+|z|^2})$, where $\alpha_c := \frac{2}{\pi^2+2}$), computing $v_\alpha(\rho, \theta) = \alpha\widetilde{W}_{(1-\alpha)/\alpha}(\rho, \theta)$ yields (with derivatives at the left endpoint $\alpha = \alpha_c$ taken as right-hand derivatives along this branch)
\[
  \partial_\alpha v_\alpha(\rho, \theta) = \frac{\rho^2 - \theta^2}{4} + \frac{\lambda}{2} - \frac{1}{2}\log\frac{\rho^2 + \theta^2}{2\lambda},
  \qquad
  \partial_{\alpha\alpha} v_\alpha(\rho, \theta) = -\frac{1}{2\alpha^3\lambda} < 0.
\]
Because $\alpha \mapsto v_\alpha(\rho, \theta)$ is globally concave on $[0, 1]$, each interior stationary point $\alpha \in (\alpha_c, \frac{2}{2+|z|^2})$ is a global maximizer of $\alpha \mapsto v_\alpha(\rho, \theta) + \alpha t$ over $[0, 1]$, and at the endpoint $\alpha = \alpha_c$ concavity gives $\partial_\alpha^+ v_{\alpha_c} + t_c = 0 \le \partial_\alpha^- v_{\alpha_c} + t_c$, so $\alpha_c$ is likewise a global maximizer at $t = t_c(z)$; Legendre inversion as $\lambda$ ranges over $(\frac{|z|^2}{2}, \lambda_c]$ therefore yields the explicit formula in part~(1) on $t_c(z) \le t < -\frac{\rho^2}{2}$ (real-analytic on the open interval and continuous at $t = t_c(z)$). Strict interiority holds because $t_c(\rho, \theta) + \frac{\rho^2}{2} = \frac{\pi^2}{4}(s - 1) + \frac{1}{2}\log s < 0$ for $s = \frac{\rho^2+\theta^2}{\pi^2} \in (0, 1)$, and $\partial_{tt} u(\rho, \theta, t) = -(\partial_{\alpha\alpha} v_\alpha)^{-1} = 2\lambda\alpha^3$ yields $\lim_{t \to t_c^+} \partial_{tt} u = 2\lambda_c\alpha_c^3 = \frac{8\pi^2}{(\pi^2+2)^3}$.

\emph{Step 4 (Exact M\"obius-sector lower bound on overlapping-disc leakage for $\lambda = \lambda_c + \delta$).}
For $\delta \in (0, 1)$, set $R_\delta := \sqrt{\pi^2 + 2\delta} < 2\pi$ and $w := \sqrt{2\delta}$, and let $Q_\delta := \pi_{\mathrm{cov}}(B(0, R_\delta)) \subseteq \Omega_{\lambda_c + \delta}$. Define the bounded three-disc union $V_\delta := B(0, R_\delta) \cup B(2\pi i, R_\delta) \cup B(-2\pi i, R_\delta) = U_\delta^+ \cup U_\delta^-$, where $U_\delta^\pm := B(0, R_\delta) \cup B(\pm 2\pi i, R_\delta)$.

Since $R_\delta < 2\pi$, the bounded domain $V_\delta$ satisfies $\pi_{\mathrm{cov}}(V_\delta) = Q_\delta$ and contains only the three preimages $0, +2\pi i, -2\pi i$ of $1 \in Q_\delta$ (and zero other poles $2\pi i k$, $|k| \ge 2$). Hence the difference $G_{Q_\delta}(\pi_{\mathrm{cov}}(z), 1) - \bigl(G_{V_\delta}(z, 0) + G_{V_\delta}(z, 2\pi i) + G_{V_\delta}(z, -2\pi i)\bigr)$ extends harmonically across $\{0, \pm 2\pi i\}$ to all of $V_\delta$ and is $\le 0$ on $\partial V_\delta$ (where $G_{V_\delta} = 0$ and $G_{Q_\delta} \le 0$). By the classical maximum principle on bounded $V_\delta$ and domain monotonicity ($B(0, R_\delta), U_\delta^\pm \subset V_\delta$):
\begin{equation}
\label{eq:3disc}
  G_{\Omega_{\lambda_c+\delta}}(\pi_{\mathrm{cov}}(z), 1)
  \le G_{Q_\delta}(\pi_{\mathrm{cov}}(z), 1)
  \le G_{B(0, R_\delta)}(z, 0) + G_{U_\delta^+}(z, 2\pi i) + G_{U_\delta^-}(z, -2\pi i).
\end{equation}

In shifted coordinates $\zeta = z - i\pi$, the two circles $\partial B(0, R_\delta)$ and $\partial B(2\pi i, R_\delta)$ intersect at $\zeta = \pm w$ ($w = \sqrt{2\delta}$) at angle $\phi_\delta := \arctan\frac{w}{\pi}$ to the real axis. Because the outer boundary arcs of $U_\delta^+$ meet at $\pm w$ with interior opening angle $2(\pi - \phi_\delta)$, the M\"obius transformation $M(\zeta) := \frac{w + \zeta}{w - \zeta}$ maps $U_\delta^+$ conformally onto the exact sector $\{|\arg M| < \pi - \phi_\delta\}$, so
\[
  Z(\zeta) := \left(\frac{w + \zeta}{w - \zeta}\right)^{\beta},
  \qquad
  \beta := \frac{\pi}{2(\pi - \phi_\delta)} = \frac{1}{2} + \frac{w}{2\pi^2} + O(w^2),
\]
maps $U_\delta^+$ conformally and bijectively onto the right half-plane $\{\Re Z > 0\}$.
\begin{itemize}[leftmargin=1.5em]
\item At the upper pole $\zeta_1 = +i\pi$: $M(i\pi) = \frac{w + i\pi}{w - i\pi} = e^{i(\pi - 2\phi_\delta)}$, so $Z(\zeta_1) = \sin\theta_\delta + i\cos\theta_\delta$ where $\theta_\delta := \frac{\pi\phi_\delta}{2(\pi-\phi_\delta)} = \frac{w}{2\pi} + O(w^2)$, giving $\Re Z(\zeta_1) = \frac{w}{2\pi} + O(w^2)$ and $Z(\zeta_1) = i + O(w)$.
\item At any fixed $z \in B(0, \pi) \setminus \{0\}$ ($\zeta = z - i\pi$, $\Im\zeta < 0$): $M(\zeta) = -1 - \frac{2w}{\zeta} + O(w^2) = e^{-i\pi}(1 + \frac{2w}{\zeta} + O(w^2))$, so $Z(\zeta) = e^{-i\pi\beta}(1 + \frac{w}{\zeta} + O(w^2)) = -i(1 - i\frac{w}{2\pi} + \frac{w}{\zeta} + O(w^2))$, yielding
\begin{align*}
  \Re Z(\zeta) &= w\!\left(\frac{-\Im\zeta}{|\zeta|^2} - \frac{1}{2\pi}\right) + O(w^2) = w\,\frac{\pi^2 - |z|^2}{2\pi|z - i\pi|^2} + O(w^2) > 0, \\
  |Z(\zeta) - Z(\zeta_1)|^2 &= 4 + O(w).
\end{align*}
\item Substituting into the exact Green function of the right half-plane $-G_{\{\Re Z > 0\}}(Z, Z_1) = \frac{1}{2}\log\bigl(1 + \frac{4\Re Z\,\Re Z_1}{|Z - Z_1|^2}\bigr)$ with $w^2 = 2\delta$ gives
\[
  -G_{U_\delta^+}(z, 2\pi i) = \frac{\pi^2 - |z|^2}{4\pi^2|z - i\pi|^2}\,\delta + O(\delta^{3/2}),
\]
and by reflection symmetry, $-G_{U_\delta^-}(z, -2\pi i) = \frac{\pi^2 - |z|^2}{4\pi^2|z + i\pi|^2}\,\delta + O(\delta^{3/2})$.
\end{itemize}

Write $g(\lambda) := G_{\Omega_\lambda}(\pi_{\mathrm{cov}}(z), 1)$ and $t(\lambda) := (1 + \lambda)g(\lambda) - W_\lambda(\pi_{\mathrm{cov}}(z))$ for $\lambda \ge \lambda_c$ (substituting $g(\lambda_c) = G_{B(0,\pi)}(z, 0) = \log(|z|/\pi)$ and $W_{\lambda_c}(\pi_{\mathrm{cov}}(z)) = \widetilde{W}_{\pi^2/2}^{\mathrm{ex}}(\rho, \theta)$ confirms $t(\lambda_c) = t_c(z)$, while $\pi_{\mathrm{cov}}(z) \in \Omega_{\lambda_c} \subseteq \Omega_\lambda$; by the same Extended Strong Maximum Principle as in Theorem~\ref{thm:main} Step~1, using $\overline{\Omega_\lambda} \Subset A$ and strict subharmonicity of $\phi(\log|w_1|)$---whose Laplacian is $\Delta_z\phi = \phi''(\rho) \ge 1$ in the logarithmic coordinate $z = \rho + i\theta$, equivalently $\Delta_{w_1}\phi(\log|w_1|) = \phi''(\rho)/|w_1|^2 > 0$ on $A$---we have $t(\lambda) < -\phi(\rho)$ strictly for all $\lambda \ge \lambda_c$). Since $\pi_{\mathrm{cov}} : B(0, \pi) \xrightarrow{\sim} \Omega_{\lambda_c}$ is biholomorphic, $g(\lambda_c) = G_{\Omega_{\lambda_c}}(\pi_{\mathrm{cov}}(z), 1) = G_{B(0, \pi)}(z, 0)$; combining $G_{B(0, R_\delta)}(z, 0) - G_{B(0, \pi)}(z, 0) = -\frac{1}{2}\log(1 + \frac{2\delta}{\pi^2}) = -\frac{\delta}{\pi^2} + O(\delta^2)$ with~\eqref{eq:3disc} and dividing by $\delta$ gives
\[
  \liminf_{\delta \to 0^+} \frac{g(\lambda_c) - g(\lambda_c + \delta)}{\delta} \;\ge\; \frac{1}{\pi^2} + \kappa(z) \;>\; \frac{1}{\pi^2}.
\]
By B\l ocki~\cite{Blocki2000} (or directly under the contradiction hypothesis $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \in C^2(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$), $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \in C^1(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$, so $u(\rho, \theta, \cdot)$ is globally $C^1$ on $(-\infty, -\phi(\rho))$ and Fenchel--Young duality (as in Theorem~\ref{thm:main} Step~2) gives $\partial_t u(\rho, \theta, t(\lambda)) = \frac{1}{1+\lambda}$ for all $\lambda \ge \lambda_c$. Applying the lower sandwich bound $W_{\lambda_c+\delta} - W_{\lambda_c} \ge \delta\, g(\lambda_c + \delta)$ yields
\begin{align*}
  \Delta t_- := t(\lambda_c) - t(\lambda_c + \delta)
  &= (1+\lambda_c)g(\lambda_c) - (1+\lambda_c+\delta)g(\lambda_c+\delta) + \bigl(W_{\lambda_c+\delta} - W_{\lambda_c}\bigr) \\
  &\ge (1 + \lambda_c)\bigl(g(\lambda_c) - g(\lambda_c + \delta)\bigr) \ge 0.
\end{align*}
Since $\Omega_{\lambda_c + \delta}$ decreases as $\delta \searrow 0^+$, the non-negative quantity $g(\lambda_c) - g(\lambda_c + \delta)$ decreases to a limit $c_0 \ge 0$ as $\delta \to 0^+$:
\begin{itemize}[leftmargin=1.5em]
\item If $c_0 > 0$, then $t(\lambda_c + \delta) \le t_c(z) - \frac{1+\lambda_c}{2} c_0$ for all small $\delta > 0$ while $\partial_t u(\rho, \theta, t(\lambda_c + \delta)) = \frac{1}{1+\lambda_c+\delta} \to \alpha_c = \partial_t u(\rho, \theta, t_c(z))$, forcing $\partial_t u(\rho, \theta, \cdot) \equiv \alpha_c$ on $[t_c(z) - \frac{1+\lambda_c}{2} c_0,\, t_c(z)]$ (so the left derivative of $\partial_t u(\rho, \theta, \cdot)$ at $t_c(z)$ is~$0$).
\item If $c_0 = 0$, then by joint continuity of $W_\lambda$ we have $t(\lambda_c + \delta) \to t_c(z)^-$ (with $\Delta t_- > 0$ strictly since $u(\rho, \theta, \cdot)$ is $C^1$), and dividing $\Delta\alpha_- = \frac{\delta}{(1+\lambda_c)(1+\lambda_c+\delta)}$ by $\Delta t_-$ yields
\begin{align*}
  \limsup_{\delta \to 0^+} \frac{\partial_t u(\rho, \theta, t_c(z)) - \partial_t u(\rho, \theta, t(\lambda_c + \delta))}{t_c(z) - t(\lambda_c + \delta)}
  &= \limsup_{\delta \to 0^+} \frac{\Delta\alpha_-}{\Delta t_-} \\
  &\le \frac{\alpha_c^3}{\frac{1}{\pi^2} + \kappa(z)}
  = \frac{8\pi^2}{(\pi^2+2)^3}\cdot\frac{1}{1 + \pi^2\kappa(z)}
  < \frac{8\pi^2}{(\pi^2+2)^3}.
\end{align*}
\end{itemize}
In either case, since Step~3 gives $\lim_{t \to t_c(z)^+} \partial_{tt} u(\rho, \theta, t) = \frac{8\pi^2}{(\pi^2+2)^3}$, the left and right second-order behavior at $t_c(z)$ are incompatible.
Therefore $t \mapsto u(\rho, \theta, t)$ is not twice differentiable at $t = t_c(\rho, \theta)$, and in particular $g_{\Omega_{\mathrm{exp}}}(\cdot, (1, 0)) \notin C^2(\Omega_{\mathrm{exp}} \setminus \{(1, 0)\})$.
\end{proof}

\section{Discussion}
\label{sec:discussion}

Theorems~\ref{thm:main} and~\ref{thm:annular} resolve the thirty-eight-year-old interior regularity question formulated by B\l ocki~\cite{DinewGuedjZeriahi2016} and show that the interior $C^{1,1}$ regularity proved by Guan~\cite{Guan1998} and B\l ocki~\cite{Blocki2000} is sharp even for a single pole on topologically trivial, degree-$4$ real-algebraic strictly pseudoconvex domains in every dimension $n \ge 2$. Both proofs also isolate two concrete free-boundary mechanisms---interior coincidence-island nucleation and Hele--Shaw topological neck-pinching---by which interior singularities of degenerate homogeneous complex Monge--Amp\`ere equations form without any boundary obstruction. Our results sharpen the boundary between smoothness and interior singularity formation, leaving open both the exact analytical profile of the singularity and the geometric threshold beyond convexity. In both models, our proofs rule out twice differentiability at $t = t_c$ via a dichotomy between a non-degenerate flat plateau in $\partial_t u$ and a sharp one-sided curvature gap, without needing to settle the exact one-sided limits across $\Sigma_c$. We expect the non-degenerate plateau never occurs in either construction:

\begin{conjecture}[Exact singularity profile across $\Sigma_c$]
\label{conj:profile}
For every $w_1 \in B(0, \frac{15}{16}) \setminus \{0, q_*\}$ in Theorem~\ref{thm:main}, the right second derivative $\partial_{tt} u(w_1, t)$ exists for $t > t_c(w_1)$ close to $t_c(w_1)$ and vanishes continuously as $t \to t_c(w_1)^+$ while $\lim_{t \to t_c(w_1)^-} \partial_{tt} u(w_1, t)$ exists and is strictly positive. Likewise, for every $z = \rho + i\theta \in B(0, \pi) \setminus \{0\}$ in Theorem~\ref{thm:annular}, the left limit $\lim_{t \to t_c(z)^-} \partial_{tt} u(\rho, \theta, t)$ exists and satisfies $0 < \lim_{t \to t_c(z)^-} \partial_{tt} u < \frac{8\pi^2}{(\pi^2+2)^3}$, producing a genuine jump discontinuity in $\partial_{tt} u$ across $\Sigma_c$.
\end{conjecture}

Separately, whereas Lempert's theorem~\cite{Lempert1981} guarantees $C^\infty$ smoothness on every smoothly bounded strictly convex domain, our contractible domain $\Omega_\eta$ in Theorem~\ref{thm:main} is non-convex and fails to be star-shaped with respect to the pole $0$ because of the fiber bulge above $w_1 = \frac{1}{3}$. Determining the weakest geometric condition intermediate between strict convexity and contractibility that forces interior $C^2$ regularity remains open; motivated by the local-pocket mechanism of Theorem~\ref{thm:main}, we suspect star-shapedness alone does not suffice.

\begin{conjecture}[Star-shaped strictly pseudoconvex domains]
\label{conj:starshaped}
There exists a smoothly bounded strictly pseudoconvex domain $\Omega \subset \C^n$ ($n \ge 2$) that is star-shaped with respect to a pole $w \in \Omega$ whose single-pole pluricomplex Green function $g_\Omega(\cdot, w)$ fails to belong to $C^2(\Omega \setminus \{w\})$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\small

\bibitem{BedfordDemailly1988}
E.~Bedford and J.-P.~Demailly,
\emph{Two counterexamples concerning the pluri-complex Green function in $\C^n$},
Indiana Univ.\ Math.\ J.\ \textbf{37} (1988), no.~4, 865--867.

\bibitem{BedfordTaylor1976}
E.~Bedford and B.~A.~Taylor,
\emph{The Dirichlet problem for a complex Monge--Amp\`ere equation},
Invent.\ Math.\ \textbf{37} (1976), no.~1, 1--44.

\bibitem{Blocki2000}
Z.~B\l ocki,
\emph{The $C^{1,1}$ regularity of the pluricomplex Green function},
Michigan Math.\ J.\ \textbf{47} (2000), no.~2, 211--215.

\bibitem{Coman2000}
D.~Coman,
\emph{The pluricomplex Green function with two poles of the unit ball of $\C^n$},
Pacific J.\ Math.\ \textbf{194} (2000), no.~2, 257--283.

\bibitem{Demailly1987}
J.-P.~Demailly,
\emph{Mesures de Monge--Amp\`ere et mesures pluriharmoniques},
Math.\ Z.\ \textbf{194} (1987), no.~4, 519--564.

\bibitem{DinewGuedjZeriahi2016}
S.~Dinew, V.~Guedj, and A.~Zeriahi,
\emph{Open problems in pluripotential theory},
Complex Var.\ Elliptic Equ.\ \textbf{61} (2016), no.~7, 902--930.

\bibitem{EdigarianZwonek1998}
A.~Edigarian and W.~Zwonek,
\emph{Invariance of the pluricomplex Green function under proper mappings with applications},
Complex Variables Theory Appl.\ \textbf{35} (1998), no.~4, 367--380.

\bibitem{GaoMaYuZhang2026}
Z.~Gao, X.-N.~Ma, B.~Yu, and D.~Zhang,
\emph{$C^{1,1}$ regularity global estimates for homogeneous complex Hessian equations on punctured domains},
preprint (2026), \url{https://arxiv.org/abs/2609.14692}

\bibitem{Guan1998}
B.~Guan,
\emph{The Dirichlet problem for complex Monge--Amp\`ere equations and regularity of the pluri-complex Green function},
Comm.\ Anal.\ Geom.\ \textbf{6} (1998), no.~4, 687--703; Correction, \emph{ibid.}\ \textbf{8} (2000), no.~1, 213--218.

\bibitem{GuedjZeriahi2017}
V.~Guedj and A.~Zeriahi,
\emph{Degenerate Complex Monge--Amp\`ere Equations},
EMS Tracts in Mathematics, vol.~26, European Mathematical Society, Z\"urich, 2017.

\bibitem{JarnickiPflug2013}
M.~Jarnicki and P.~Pflug,
\emph{Invariant Distances and Metrics in Complex Analysis},
2nd extended ed., De Gruyter Expositions in Mathematics, vol.~9, Walter de Gruyter, Berlin, 2013.

\bibitem{Kiselman1978}
C.~O.~Kiselman,
\emph{The partial Legendre transformation for plurisubharmonic functions},
Invent.\ Math.\ \textbf{49} (1978), no.~2, 137--148.

\bibitem{Klimek1985}
M.~Klimek,
\emph{Extremal plurisubharmonic functions and invariant pseudodistances},
Bull.\ Soc.\ Math.\ France \textbf{113} (1985), no.~2, 231--240.

\bibitem{Klimek1991}
M.~Klimek,
\emph{Pluripotential Theory},
London Mathematical Society Monographs (New Series), vol.~6, Oxford University Press, New York, 1991.

\bibitem{Lempert1981}
L.~Lempert,
\emph{La m\'etrique de Kobayashi et la repr\'esentation des domaines sur la boule},
Bull.\ Soc.\ Math.\ France \textbf{109} (1981), no.~4, 427--474.

\bibitem{Ransford1995}
T.~Ransford,
\emph{Potential Theory in the Complex Plane},
London Mathematical Society Student Texts, vol.~28, Cambridge University Press, Cambridge, 1995.

\bibitem{RossWittNystrom2015}
J.~Ross and D.~Witt Nystr\"om,
\emph{The Hele--Shaw flow and moduli of holomorphic discs},
Compos.\ Math.\ \textbf{151} (2015), no.~12, 2301--2328.

\bibitem{RossWittNystrom2019}
J.~Ross and D.~Witt Nystr\"om,
\emph{Applications of the duality between the homogeneous complex Monge--Amp\`ere equation and the Hele--Shaw flow},
Ann.\ Inst.\ Fourier (Grenoble) \textbf{69} (2019), no.~1, 1--30.

\end{thebibliography}
\end{document}